\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,mathtools,booktabs,array,microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[pdftitle={Non-APN patched monomials in odd characteristic},colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{xcolor}
\usepackage{enumitem}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\kbar}{\overline{\mathbb F}_p}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\dd}{\delta}

\title{Non-APN patched monomials in odd characteristic:\\ monodromy and Frobenius orbit methods}
\author{}\date{\vspace{-1.6em}}
\begin{document}
\maketitle
\begin{abstract}
We investigate the differential uniformity of the patched monomials
$F_{d,u}(x)=(\eta(x)+u)x^d$ over finite fields of odd characteristic, where $\eta$ is the quadratic character and $u\notin\{0,\pm1\}$. Motivated by Question~8.6 of Bartoli and St\u{a}nic\u{a}, we develop two complementary methods. For fixed exponents, a three-branch collision curve and a norm criterion reduce the non-APN problem to absolute irreducibility of a scaled difference-polynomial fibre product. We establish new results for exponents $d=mp^s+1$, including every odd prime $m\ne p$, six specified odd composite multipliers in every admissible odd characteristic, and general odd multipliers when $p>m$. We also treat several odd-exponent families by passing to a centered quotient. For varying exponents $d=p^k+1$, we determine the unsigned value distribution of the mixed branch when the relative extension degree is odd and give a projective parametrization of its largest fibres. For the near-half exponents over $\F_{3^n}$, $k=(n\pm1)/2$ with $n$ odd, a two-dimensional Frobenius correspondence, local monodromy and explicit polynomial certificates yield a computer-assisted APN classification: the only nondegenerate APN cases occur at $n=3$, with $u^3-u=\pm1$. The finite computation is independently replayable. We also establish cancellation for fixed rational slopes of $k/n$ and identify the remaining obstruction to a bound uniform in all $p,k,n$.
\end{abstract}

\section{Introduction and main results}
Let $q=p^n$ be an odd prime power, and let $\eta$ be the quadratic character of $\F_q$, extended by $\eta(0)=0$. For a function $F:\F_q\to\F_q$, define
\begin{equation}
 \Delta_F(a,b)=\#\{x\in\F_q:F(x+a)-F(x)=b\},\qquad
 \dd_F=\max_{a\ne0,\,b\in\F_q}\Delta_F(a,b).
\end{equation}
A function with $\dd_F=2$ is almost perfect nonlinear (APN); $\dd_F=1$ is the planar case. In particular, a three-solution differential equation rules out both possibilities. We study
\begin{equation}\label{eq:F}
 F_{d,u}(x)=(\eta(x)+u)x^d,\qquad d\ge1,\qquad u\in\F_q\setminus\{0,1,-1\}.
\end{equation}
Bartoli and St\u{a}nic\u{a} \cite{BS} investigated this family and asked, in their Question~8.6, for classes of exponents for which the APN property fails over sufficiently large fields. A fixed-exponent argument need not give a uniform result for an exponent varying with the extension degree. We keep these two problems separate.

Our first result concerns wild ramification in the polynomial difference map. Write $P=p^s$, $s\ge1$, and set
\begin{equation}\label{eq:constants}
\begin{aligned}
 B_d&=(d-1)(6d-1),\qquad G_d=1+16d(d-1)(2d-5)+8B_d,\\
 T_d&=\bigl(G_d+\sqrt{G_d^2+32B_d-1}\bigr)^2.
\end{aligned}
\end{equation}
\begin{theorem}\label{thm:mainwild}
Let $d=mp^s+1$, where $m\ge3$ is odd and $p\nmid m$. Suppose that at least one of the following holds:
\begin{enumerate}[label=(\roman*),nosep]
\item $m$ is prime;
\item $p>m$;
\item $m\in\{9,15,21,25,27,35\}$.
\end{enumerate}
Then, for every nondegenerate $u$ and $q>T_d$, one has $\dd_{F_{d,u}}\ge3$. The conclusion holds for both residue classes of $q$ modulo four.
\end{theorem}
The proof uses a decomposition obstruction that applies to every admissible odd multiplier, not merely to the listed families. It reduces possible inner degrees to $cP$ with $m=c(1+2vP)$. For comparison, we also give a fixed-degree result outside a finite, effectively describable set of characteristics (Section~\ref{sec:fixed}), and cover the additional odd exponent families in Proposition~\ref{prop:evenmult}.

Our second principal result concerns a genuinely varying exponent. The small-field exception is essential.
\begin{theorem}\label{thm:half}
Let $q=3^n$ with $n\ge3$ odd, and $k=(n-1)/2$ or $(n+1)/2$. For $u\in\F_q\setminus\{0,\pm1\}$,
\begin{equation}\label{eq:classification}
 F_{3^k+1,u}\text{ is APN}\quad\Longleftrightarrow\quad n=3\ \text{and}\ u^3-u\in\{1,-1\}.
\end{equation}
In particular, for $q>27$ its differential uniformity is at least three.
\end{theorem}
The proof for $n\ge15$ combines an explicit square-root error bound with low-degree polynomial identities; proper-subfield parameters at $n=15$ are handled by finite certificates. The remaining six extension degrees are verified directly. This is a computer-assisted theorem, not a claim that the finite exceptions follow solely from an asymptotic estimate. In particular, the exceptions at $q=27$ show that the unqualified non-APN statement for $p^k+1$ printed in \cite[Theorem~6.1]{BS} requires a size restriction or other qualifications. Its proof invokes a sufficiently large field.

For a general varying exponent we write $g=\gcd(k,n)$, $Q=p^g$ and $N=n/g$. The following statement describes part of the range beyond Theorem~\ref{thm:half}.
\begin{theorem}\label{thm:slopes}
Fix an odd prime $p$, integers $j\ge2$, $1\le b<j$, $\gcd(b,j)=1$, and a nonzero integer $a$. Suppose $jk=bn+a$, $1\le k<n$, $N$ is odd, and $u\notin\F_Q$. For all sufficiently large $n$ (with these conditions),
\begin{equation}\label{eq:slopedelta}
 \dd_{F_{p^k+1,u}}\ge Q+1.
\end{equation}
The sufficient size is uniform in $u$, but may depend on $p,j,a$. For $j\ge6$, the character-sum error in the proof is $O_{p^{|a|},j}(q^{1-1/j})$; for smaller $j$ we use $O_{p^{|a|},j}(q^{1-1/(2j)})$.
\end{theorem}
When $N$ is even, an elementary zero-difference construction already gives $\dd_F\ge Q$. The subfield layer $u\in\F_Q$ with $N$ odd reduces to the quadratic patched monomial on $\F_Q$, so \cite[Theorem~3.3]{BS} covers $Q>125$. These statements do not imply an absolute threshold independent of $p,k,n$.

The paper is organized around two geometric constructions. Sections~\ref{sec:branches}--\ref{sec:wild} establish the fixed-exponent method and its monodromy input. Section~\ref{sec:fibres} derives the mixed-branch value distribution. Sections~\ref{sec:cohom}--\ref{sec:finite} prove the near-half classification and describe the certificates. Section~\ref{sec:slopes} treats general rational slopes. The last section states precisely the remaining questions. All computer-dependent statements are accompanied by reproducible scripts and, where appropriate, directly checkable witnesses.

\section{Branch equations and a general collision criterion}\label{sec:branches}
\subsection{Notation and normalization}
We use $\kbar$ for an algebraic closure of the prime field. Absolute irreducibility and geometric monodromy are over this field. In the fixed-degree sections put
\begin{equation}\label{eq:HrKr}
 H_d(T)=(T+1)^d-T^d,\qquad r=\frac{u-1}{u+1},\qquad K_r(T)=(T+1)^d-rT^d.
\end{equation}
Here $r\notin\{0,\pm1\}$. The letter $P$ always denotes a power of the characteristic; the notation $Q$ for a subfield size is used only in the varying-exponent sections. The auxiliary multipliers $m$ and $s$ in $d=mp^s+1$ are not the field extension degree $n$. When discussing character subsets we use $s_S=|S|$.

For an increment $a\ne0$ put $x=at$ and divide the differential value by $a^d(u+1)$. The signs of $t,t+1$ relative to $\eta(a)$ determine four branches. Away from endpoints $0,-1$, three of them are
\begin{equation}\label{eq:three}
 H_d(X)=rH_d(Z)=K_r(Y),
\end{equation}
with target sign vector, in the order $(X,X+1,Z,Z+1,Y,Y+1)$,
\begin{equation}\label{eq:target}
 (1,1,-1,-1,-1,1)\quad\text{or its simultaneous negative}.
\end{equation}
Indeed, choose $\eta(a)=\eta(X)$; the actual signs of the inputs in the first, second and mixed branch then are $(+,+)$, $(-,-)$ and $(-,+)$, respectively. The three inputs are distinct because their sign patterns differ. Changing $u$ to $-u$ preserves differential uniformity: scale the input by a nonsquare and multiply the output by a nonzero scalar. This replaces $r$ by $r^{-1}$.

We record two additional elementary reductions. If $d=p^e d_0$ with $p\nmid d_0$, then $F_{d,u}$ is an output Frobenius transform of $F_{d_0,v}$ for the unique $v$ with $v^{p^e}=u$. Also, the square $d$-th roots of unity $\zeta\ne1$ yield distinct zero-difference inputs $a/(\zeta-1)$. Hence
\begin{equation}\label{eq:subgroup}
 \dd_{F_{d,u}}\ge\gcd\bigl(d,(q-1)/2\bigr)-1.
\end{equation}
For $d_0=1$ and $q>11$, the larger of the two same-sign classes has size $(q-1)/4$ if $q\equiv1\pmod4$ and $(q-3)/4$ otherwise, by the quadratic character sum of $t(t+1)$. Thus a constant same-sign branch has at least three inputs. Thus pure characteristic powers cause no large-field obstruction.

\subsection{Fibre products and norms}
\begin{lemma}\label{lem:monodromy}
Let $f,g$ be separable polynomials over an algebraically closed field and let $L_f,L_g$ be their Galois closures over the rational value field $k(t)$. Put $I=L_f\cap L_g$. If $\Gal(L_f/I)$ acts transitively on the roots of $f(X)-t$, or the analogous condition holds for $g$, then $f(X)-g(Z)$ is absolutely irreducible. In particular, if both geometric monodromy groups are primitive of the same degree and their Galois closures have the same degree but are distinct, the criterion holds.
\end{lemma}
\begin{proof}
The Galois group of the compositum projects surjectively to each group and contains $\Gal(L_f/I)\times\{1\}$. First move the second coordinate of an ordered pair of roots by surjectivity, then the first using the transitive kernel. Thus the group is transitive on the product, equivalently the fibre product is irreducible. A nontrivial normal subgroup of a primitive permutation group is transitive. Equal closure degrees and distinct closures ensure a nontrivial kernel.
\end{proof}
In particular this criterion works without tame ramification. If a branch value occurs in only one closure, its inertia group lies in the corresponding kernel; transitivity of the normal closure of that inertia group suffices as well. If the two closures coincide, an alternative argument is needed.

\begin{lemma}\label{lem:norm}
Suppose $d$ is even, $p\nmid d$, the polynomial $H_d(X)-rH_d(Z)$ is absolutely irreducible, and neither $K_r(Y)+1$ nor $K_r(Y)-r$ is a square over $\kbar$. Then the six functions in \eqref{eq:target} have independent square classes in the function field of \eqref{eq:three}.
\end{lemma}
\begin{proof}
Put $D=d-1$. The same-sign fibre product has degree $D^2$ over the common value field. Since $K_r$ has degree $d$ and $\gcd(d,D^2)=1$, adjoining $Y$ preserves irreducibility: the compositum has degree divisible by $d$ and $D^2$, hence their product. Over $\kbar(Y)$ the extension degree is $D^2$, odd. The norms of the six functions are, modulo squares,
\begin{equation}\label{eq:norms}
 K_r-1,\ K_r+1,\ K_r-r,\ K_r+r,\ Y,\ Y+1.
\end{equation}
This follows by taking the constant term of each of the polynomial equations for $X$ or $Z$ and then using the odd remaining extension degree. The four displayed value fibres are disjoint because $r\ne0,\pm1$. The endpoint $Y=0$ is a simple root of $K_r-1$ and $Y=-1$ a simple root of $K_r+r$ (as $p\nmid d$). Since $d$ is even, each of these two fibres has another odd-multiplicity root, away from the endpoints. The other two fibres have an odd-multiplicity root by hypothesis. Taking valuations at these four roots forces the exponents of the four norm polynomials to vanish in any square relation, and the endpoint valuations then force the exponents of $Y,Y+1$ to vanish. A square relation before taking norms would give one afterwards.
\end{proof}
For odd $d$ we will use direct local valuations instead of the norm criterion.

\begin{proposition}\label{prop:genus}
Suppose $p\nmid d$, $d\ge3$, the same-sign fibre product is absolutely irreducible, and the six endpoint functions on \eqref{eq:three} have independent geometric square classes. Then $q>T_d$ implies $\dd_{F_{d,u}}\ge3$, with $T_d$ defined in \eqref{eq:constants}.
\end{proposition}
\begin{proof}
The base curve has degree $M=dD^2$ over the common value field, $D=d-1$. Its projective closure is a complete intersection of degrees $D,d$; the leading equations at infinity have only finitely many solutions, so no curve component is introduced there. Its normalization has genus $g_0\le1+dD(2d-5)/2$, by the arithmetic genus formula. This bound does not assume tame ramification. The number of geometric points at which an endpoint function vanishes or has a pole is at most
\begin{equation}
 4dD+2D^2+D=B_d.
\end{equation}
Indeed the coordinate maps $X,Z$ have degree $dD$, and $Y$ degree $D^2$. Above infinity the common value has pole order divisible by $dD$; there are at most $D$ such points. The five ratios of the last five endpoint functions to $X$ are independent modulo squares. Adjoin their square roots after multiplying by the appropriate constants from $\F_q^*$ to enforce \eqref{eq:target}. The resulting degree-$32$ Kummer cover is geometrically irreducible. At each of the at most $B_d$ branch points its inertia has order at most two (over the algebraic closure the local square-class group of a Laurent series field has order two). Riemann--Hurwitz gives $g\le1+32(g_0-1)+8B_d\le G_d$. Hasse--Weil, after removing at most $32B_d$ boundary points, gives a point provided $q+1-2G_d\sqrt q-32B_d>0$. This is exactly the stated sufficient condition. The sign argument following \eqref{eq:target} completes the proof.
\end{proof}

\section{Fixed degrees outside finitely many characteristics}\label{sec:fixed}
This section provides a complementary result for fixed $d$ not necessarily of the form in Theorem~\ref{thm:mainwild}. The exceptional characteristics are effective but not claimed to be minimal.
\begin{theorem}\label{thm:fixed}
For each fixed even $d\ge4$ or odd $d\ge7$, there exists a finite set $\mathfrak P_d$ of primes such that, for $p\notin\mathfrak P_d$ odd and every nondegenerate $u$, $q>T_d$ implies $\dd_{F_{d,u}}\ge3$.
\end{theorem}
\begin{proof}
Work first over $\mathbb C$. The finite critical points of $H_d$ are $1/(\zeta-1)$, with $\zeta\in\mu_{d-1}\setminus\{1\}$, and their values are $(\zeta-1)^{1-d}$. For even $d$, the values are distinct: their absolute values are $(2\sin(\pi j/(d-1)))^{1-d}$ and equality occurs only for the pair $j,d-1-j$, whose values are opposite. Thus $H_d$ is Morse, with symmetric monodromy (the finite transpositions generate a transitive group, since a tame cover of the projective line branched only at infinity is trivial). Its critical-value second moment is nonzero since the values are nonzero purely imaginary numbers. These properties survive reduction outside finitely many primes, obtained from the corresponding cyclotomic differences, moment and denominators, and the primes dividing $d(d-1)$. The moment shows that the only possible scaling stabilizers are $\pm1$. Lemma~\ref{lem:monodromy} proves the required same-sign irreducibility.

For even $d\ge6$, $K_r-c$ cannot be a square in good characteristic. In characteristic zero any critical point in a value fibre satisfies $(Y+1)^{d-1}=c$ and $Y^{d-1}=c/r$, so a critical fibre contains at most two critical points (intersection of two circles). This property holds in all but finitely many characteristics uniformly in $r,c$: if three distinct roots existed, their ratios with the first root, and those of their translates by one, would give pairs $(\zeta_i,\xi_i)$ of $(d-1)$-st roots of unity, satisfying $(\zeta_i-\xi_i)Y_1=\xi_i-1$ for $i=2,3$. Each admissible pair of equations has a nonzero cyclotomic determinant in characteristic zero, by the circle argument. Exclude primes dividing the norms of these finitely many nonzero determinants. All critical points are simple as roots of $K_r'$ when $p\nmid d(d-1)$. A square fibre would require $d/2\ge3$ double roots, impossible. For $d=4$, comparing coefficients in $(1-r)Y^4+4Y^3+6Y^2+4Y+1-c=(aY^2+bY+c_0)^2$ gives $a=c_0$, $a^2=1-r$ and $r(r+1)=0$, excluded. Lemma~\ref{lem:norm} now applies.

For odd $d\ge7$ write $D=d-1=2h$ and $H_d(X)=J((X+1/2)^2)$ with $\deg J=h$. The noncentral critical points pair under $X\mapsto-X-1$. The finite critical values of $J$ have alternating signs and strictly decreasing absolute values when ordered by $1\le j<h$ in the above sine formula. They are distinct, their sum is nonzero, and they are distinct from $J(0)$, the central value. Also $J'(0)\ne0$. Exclude finitely many primes so these properties and tameness persist. Then $J$ has symmetric monodromy and its critical-value set has trivial scaling stabilizer (by the first moment). Lemma~\ref{lem:monodromy} gives irreducibility of $J(S)-rJ(T)$. At $S=0$, $J(T)=r^{-1}J(0)$ has a nonzero simple root: $r\ne1$, $J(0)\ne0$, and at most one double root can occur in a fibre of degree $h\ge3$. This isolates the square class of $S$; interchanging the variables isolates $T$. Adjoining their square roots recovers the same-sign curve. Every finite fibre of $H_d$ has a simple root: at most two double roots can occur, or a single central double root. For the odd case the identities
\begin{equation}\label{eq:reciprocal}
 K_r(Y)-1=Y^d(H_d(1/Y)-r),\qquad
 K_r(Y)-r=-r(Y+1)^d\bigl(H_d(-1/(Y+1))-r^{-1}\bigr)
\end{equation}
show that the endpoint mixed fibres each have a nonendpoint simple root. At $X=0$ or $-1$ use the common value $1$, choose a simple root of $H_d(Z)=r^{-1}$ and a nonendpoint simple root of $K_r-1$. This isolates $X$ and $X+1$ separately. At $Z=0,-1$ use value $r$ and the second identity to isolate $Z,Z+1$. Then at $Y=0,-1$ choose simple roots in both other branches; since the first four exponents in a square relation already vanish, the two remaining exponents vanish as well. Proposition~\ref{prop:genus} concludes the proof.
\end{proof}

\begin{remark}
For odd $d\ge3$, $q\equiv1\pmod4$ and $p\nmid d$, one can avoid the same-sign fibre product altogether. Choose between $r,r^{-1}$ so that $H_d-r$ is not a square; both cannot be squares since their difference is a nonzero constant. The curve $H_d(X)=K_r(Y)$ is absolutely irreducible by coprime degrees. Identity~\eqref{eq:reciprocal} gives a nonendpoint odd-multiplicity root of $K_r-1$. Since $H_d'(0),H_d'(-1)\ne0$, valuations isolate $X,X+1$; at $Y=0$ use a simple endpoint of $H_d-1$, and at $Y=-1$ use an odd-multiplicity root of $H_d-r$, to isolate $Y,Y+1$ after the first two exponents vanish. The corresponding three-ratio Kummer cover has genus at most $4d^2-4d-1$ (plane arithmetic genus and at most $4d-1$ boundary points). With the prescribed signs, the reflection $Y\mapsto-Y-1$ gives a second mixed solution of the actual differential equation, because $\eta(-1)=1$ and $d$ is odd. It is distinct from $Y$ since a fixed point could not have opposite signs. Thus a sufficient condition is $q+1-2(4d^2-4d-1)\sqrt q-8(4d-1)>0$. This conclusion has no exceptional characteristic beyond $p\mid d$, which is removed by the Frobenius reduction.
\end{remark}

\subsection{The remaining small fixed degrees}
The same conclusion of Theorem~\ref{thm:fixed} holds for $d=3,5$ in characteristic $p>5$. The two square-class degeneracies at each degree have to be treated explicitly. We include the argument to specify the scope of the fixed-degree result.
For $d=3$ put $f=X(X+1)$, $g=Z(Z+1)$. Then $H_3=3f+1$; the same-sign curve is a nonsingular conic after centering and is irreducible since $r\ne1$. Except for $r=4,1/4$, both $H_3-r$ and $H_3-r^{-1}$ have simple roots, and the odd-degree valuation proof in Theorem~\ref{thm:fixed} applies. By replacing $u$ by $-u$, it remains to consider $r=4$. In that case
\[
 f=(2Z+1)^2,\qquad g=-\tfrac14(Y+1)(Y-1)^2.
\]
The four classes $X,Z,Z+1,Y$ are independent. At $Z=0,-1$ use $Y=-1$ (a simple root of $K_4-4$) and a simple root of $H_3(X)=4$ to isolate $Z,Z+1$. At infinity the pole orders of $X,Y$ are three and two, respectively, since the tame local indices of the two degree-two and one degree-three covers have least common multiple six. This isolates $X$. To see that $Y$ is not a square, the same-sign function field over the common value is biquadratic; its quadratic subextensions, after the coprime degree-three base change to $\kbar(Y)$, come from quadratic extensions of the value field. If $Y$ were a square there, $Y$ would have square class $a(K_4(Y))$ for a rational function $a$ of the value. The order at $Y=0$ forces $a$ to have odd order at value $1$. But $K_4(Y)-1=-3Y(Y^2-Y-1)$ has another simple root, giving a contradiction. Put $e=\eta(-1)$. Prescribe $\eta(X)=e$, $\eta(Z)=\eta(Z+1)=\eta(Y)=-e$ using these four independent classes. The displayed identities give $\eta(X+1)=e$, $\eta(Y+1)=e$, as required.

For $d=5$, write $H_5(X)=J((X+1/2)^2)$ where $J(T)=5(T+1/4)^2-1/4$. The curve $J(S)=rJ(T)$ is a nonsingular conic. The square classes of $S,T$ are independent except possibly at $r=-4,-1/4$: for all other parameters isolate each by taking a nonzero simple root in the opposite fibre over its zero. For $r=-4$, $S$ is still isolated and $T$ has odd pole order at either of the two points at infinity of the conic; for $r=-1/4$ interchange them. Thus the same-sign curve is absolutely irreducible in all cases. The only square finite fibre of $H_5$ is $H_5+1/4$. Consequently, when $r\notin\{-4,-1/4\}$ the six endpoint classes are independent by the odd-degree argument above. For $r=-4$ set $f=X(X+1)$ and $z=Z+1/2$. The equation implies $(f+1/2)^2=-4z^4-2z^2$, and hence $f=(z+(f+1/2)/(2z))^2$. The five classes $X,Z,Z+1,Y,Y+1$ are independent: at $Y=-1$ use a nonendpoint simple root of $H_5(Z)-1=5Z(Z+1)(Z^2+Z+1)$ and a simple root of $H_5(X)+4$ to isolate $Y+1$. Next use $Z=0,-1$ with the same simple $X$ and $Y=-1$ to isolate $Z,Z+1$. At infinity the tame pole orders of $X,Y$ are five and four, isolating $X$. Finally $Y$ is not a square: the Galois closure of the same-sign degree-16 cover has power-of-two degree, since each degree-four map is a composition of two quadratics. It is disjoint from the degree-five mixed cover. Every quadratic subextension over $\kbar(Y)$ therefore comes from the value field. The simple root at $Y=0$ and another odd-multiplicity root of $K_r-1$ (by \eqref{eq:reciprocal}, since $H_5+4$ is not a square) exclude the class of $Y$ exactly as for $d=3$. Prescribe the five absolute signs in \eqref{eq:target}; the square identity for $f$ supplies the sixth. Replace $u$ by $-u$ for the case $r=-1/4$.
In both exceptional constructions the number of added square roots is at most five, and all bad points belong to the endpoint and pole set of Proposition~\ref{prop:genus}. The same genus and deletion bounds are thus valid. This establishes the claimed $q>T_d$ criterion also at $d=3,5$, $p>5$.

\section{Wild monodromy for exponents \texorpdfstring{$mp^s+1$}{m P + 1}}\label{sec:wild}
Throughout this section let $m\ge3$ be odd, $p\nmid m$, $P=p^s$ with $s\ge1$, and $d=mP+1$. We prove Theorem~\ref{thm:mainwild} without a generic-characteristic restriction. Put
\begin{equation}\label{eq:wildH}
 D_m(X)=(X+1)^m-X^m,\qquad H_d(X)=XD_m(X)^P+(X+1)^{mP},\qquad H_d'=D_m^P.
\end{equation}
The finite critical points, indexed by $\zeta\in\mu_m\setminus\{1\}$, are $t_\zeta=(\zeta-1)^{-1}$, with values $v_\zeta=(\zeta-1)^{-mP}$. The derivative has order $P$ at each. Expanding $H_d(t_\zeta+T)-H_d(t_\zeta)$, the coefficient of $T^P$ is nonzero exactly when $\zeta^{P-1}\ne1$, and the coefficient of $T^{P+1}$ is nonzero. Consequently the finite ramification indices are
\begin{equation}\label{eq:local}
 e_\zeta=\begin{cases}P+1&\zeta\in\F_P,\\ P&\zeta\notin\F_P.\end{cases}
\end{equation}
There are $\gcd(m,P-1)-1$ tame finite critical points and $m-\gcd(m,P-1)$ wild ones. The equality $v_{\zeta^{-1}}=-v_\zeta$ will be useful below.

\subsection{An elementary decomposition obstruction}
\begin{lemma}\label{lem:affine}
If $H_d(\alpha X+\beta)=rH_d(X)$ with $\alpha r\ne0$, then $(\alpha,\beta,r)=(1,0,1)$ or $(-1,-1,-1)$.
\end{lemma}
\begin{proof}
First, the only projective classes of linear $m$-th powers in $\langle X^m,(X+1)^m\rangle$ are $[X^m]$ and $[(X+1)^m]$. Indeed, if $(X+c)^m=AX^m+B(X+1)^m$, the leading and next coefficients give $A+B=1$, $B=c$, and the constant and linear coefficients give $c^m=c^{m-1}=c$. Hence $c=0$ or $1$. Differentiating the asserted identity for $H_d$ and taking $P$-th roots shows $D_m(\alpha X+\beta)=\gamma D_m(X)$ with $\alpha\gamma^P=r$. Substitution in \eqref{eq:wildH} gives
\[
 (\alpha X+\beta+1)^{mP}=r(X+1)^{mP}-\beta\gamma^P D_m(X)^P.
\]
Taking $P$-th roots proves that $(\alpha X+\beta+1)^m$ lies in the two-dimensional space, as does $(\alpha X+\beta)^m$. The affine map must preserve or exchange the two roots $0,-1$. This gives the two asserted maps and their scalars, since $d$ is even.
\end{proof}

\begin{theorem}\label{thm:decomp}
If $H_d=A\circ B$ is a nontrivial polynomial decomposition over $\kbar$, then for some proper divisor $c$ of $m$ and integer $v\ge1$,
\begin{equation}\label{eq:decomp}
 m=c(1+2vP),\qquad \deg B=cP,\qquad \deg A=1+2vP,\qquad 1<c<m.
\end{equation}
Furthermore some finite value fibre of $H_d$ contains at least $cP$ critical points. In particular $H_d$ is indecomposable if $m<3(2P+1)$, if $m$ is prime, or if its largest finite critical-value multiplicity is less than $3P$.
\end{theorem}
\begin{proof}
Write $b_0=\deg B$; both factors are separable. At a point over a critical point of $A$, the indices and derivative orders obey
\begin{equation}\label{eq:chain}
 e_H=e_Ae_B,\qquad \ord_xH'=e_B\ord_{B(x)}A'+\ord_xB'.
\end{equation}
A fibre over a critical point of $A$ consists only of critical points of $H_d$ and cannot mix the indices $P$ and $P+1$, which are coprime. If the index is $P$ and both factors are ramified, then $e_A,e_B$ are positive powers of $p$ greater than one, and the right side of \eqref{eq:chain} is at least $e_Ae_B+e_B>P$, a contradiction. Hence in a wild outer critical fibre $e_A=P$, $e_B=1$. In a tame outer critical fibre all $e_B$ are equal and prime to $p$.

We first exclude $1<b_0\le P$. Any critical point of $B$ not over a critical point of $A$ would have derivative multiplicity $P$, impossible since $\deg B'\le b_0-1$. In a fibre over a critical point of $A$ the orders of $B'$ at its roots are equal, by the preceding tame and wild analysis. On any non-diagonal component of $B(X)=B(Y)$ with function field $K$, let the coordinates be $x,y$. Then $[K:\kbar(x)]\le b_0-1$. The ratio $B'(x)/B'(y)$ has no zero or pole: over a finite common value the equal inner indices imply equal valuations of the corresponding local coordinates, and at infinity $x,y$ have equal pole orders. The ratio is constant. The chain rule and \eqref{eq:wildH} give $D_m(x)=\gamma D_m(y)$ for some $\gamma\ne0$. As $H_d(x)=H_d(y)$,
\[
 \gamma^P x-y=\left(\frac{(y+1)^m-(x+1)^m}{D_m(y)}\right)^P.
\]
Its pole divisor has degree at most $b_0-1<P$. A nonconstant $P$-th power has pole divisor degree divisible by $P$, so the left side is constant. Thus $y=\gamma^Px+c_0$, giving a nontrivial affine symmetry with scalar $1$, contrary to Lemma~\ref{lem:affine}.

Next exclude a tame outer critical point $w$. Its inner fibre is of the form $B(X)-w=C B_1(X)^e$, where $B_1$ is the product of $j_0$ distinct linear factors and $e$ is the common inner ramification index. Since the fibre contains only tame critical points, $j_0\le\gcd(m,P-1)-1<P$. If $j_0>1$, $H_d$ factors through $B_1$ with prohibited inner degree; if $j_0=1$, $B$ is a translated pure power of degree greater than one with $p\nmid e$, giving a forbidden affine symmetry. All outer finite critical points must therefore be wild with index $P$ and unramified inner fibres. At least one exists, since otherwise $A'$ is constant and $(m-1)P=\deg H_d'=\deg B'\le b_0-1\le mP/2-1$.

Let $t$ be the number of finite critical points of $A$ and $h_B$ the number of critical points contributed by $B$ outside their inverse images. All the latter have derivative order $P$. Counting zeros of $H_d'$ yields
\begin{equation}\label{eq:derdegree}
 m-1=tb_0+h_B,\qquad \deg B'=Ph_B.
\end{equation}
Write $b_0=cp^e$, $c\mid m$, $e\le s$. Since $b_0>P$, $c>1$. Reducing the first equation modulo $c$ gives $h_B\equiv-1\pmod c$; the second gives $0\le h_B<c$. Thus $h_B=c-1$. If $e<s$, the bound $P(c-1)\le cp^e-1$ is impossible, so $b_0=cP$. Now $m/c=1+tP$, and $t$ is positive and even since $m,c,P$ are odd. This proves \eqref{eq:decomp}. A wild outer critical fibre contains $cP$ distinct critical points with one common $H_d$-value, proving the remaining claim.
\end{proof}
By L\"uroth's theorem and the unique point over infinity of a polynomial map, indecomposability over $\kbar$ is equivalent to primitivity of the geometric monodromy group.

\subsection{The monodromy input in arbitrary admissible characteristic}
We use the following consequence of the minimal-degree theorem of Liebeck and Saxl \cite{LS}: a primitive group of degree $D$ with minimal support size $\mu(G)<D/3$ is contained in a wreath product $S_M\wr S_a$ in its product action on $a$ copies of the $t$-subsets of an $M$-set, and contains $A_M^a$. In particular $D=\binom Mt^a$, where the notation means $(\binom Mt)^a$; take $1\le t\le M/2$. The natural action corresponds to $a=t=1$. We spell out the exclusions because wild inertia is not in general a single cycle.

\begin{lemma}\label{lem:smallmotion}
If $H_d$ is indecomposable and has at least four distinct finite critical values, its geometric monodromy $G$ of degree $D=mP$ satisfies $\mu(G)<D/3$. If either $m$ is prime or $p>m$, then $G$ contains $A_D$.
\end{lemma}
\begin{proof}
Choose a finite value with at most $(m-1)/4$ critical points. If it has wild ramification, a nontrivial wild inertia element moves only wild orbits of size $P$ (it fixes the tame and unramified roots). If all finite ramification there is tame, the inertia is cyclic and its generator moves at most $(m-1)(P+1)/4$ roots. Thus in both cases $\mu(G)\le(m-1)(P+1)/4<D/3$.

Suppose first that $m=\ell$ is prime. As $v_\ell(D)=1$, $a=1$. For $t\ge2$ the $p$-adic valuation of a binomial coefficient is at most $\lfloor\log_p M\rfloor$ (Kummer's carry formula). Hence $M\ge P$; also $M\ge\ell$. From $\binom M2\le\ell P$ we have $P\le2\ell+1$. For $\ell\ge17$ the bound $\binom\ell3>\ell(2\ell+1)$ excludes $t\ge3$. For $\ell=3,5,7,11,13$ the finite inequalities $\max(P,\ell)\le M$, $\binom M2\le\ell P$, $P\le2\ell+1$ leave only $(\ell,P,M,t)=(5,7,7,3),(7,5,7,3)$ with $t\ge3$ (direct integer substitution). In each case the finite critical points are wild, and a nontrivial $p$-element on the underlying seven-set fixes no three-subset, whereas finite inertia fixes unramified roots. Thus these cases are impossible.

For $t=2$, $M(M-1)=2\ell P$ forces the relations $P=2\ell\pm1$ or $\ell=2P\pm1$, since the consecutive factors are coprime. If $P=2\ell+1$, all $\ell$-th roots belong to $\F_P$ and $(\zeta-1)^\ell\in\{\pm1\}$, contrary to having four values. In the other cases $P\not\equiv1\pmod\ell$, so all critical points are wild. Let $W$ be the wild inertia of the chosen smallest fibre. In the actual action its orbits have size $1$ or $P$: on an inertia orbit of size $P$ the normal $p$-subgroup is transitive because the tame quotient has order prime to $p$. In the two-subset action, let $L>1$ be the length of a $W$-orbit on the underlying $M$-set. Because $p$ is odd, no two-subset within that orbit is fixed and the stabilizer of any such pair fixes its two points individually. All these pair orbits have size $P$. Thus $P\mid\binom L2$, and their lengths are at least $L$, implying $L=P$. If $M=P$ or $P+1$, $W$ cannot fix a two-subset, contradiction. If $M=2P$ or $2P+1$, one nontrivial orbit moves at least $P(M-P)+\binom P2>D/3$ pairs, contradicting the support bound on $W$. This excludes all nonnatural actions for prime $m$.

Now let $p>m$, and suppose $m$ is composite (so $m\ge9$). For $a=1$, $t\ge2$ implies $P\le2m+1$ by the same carry bound; hence $s=1$. The inequality $\binom p3>mp$ excludes $t\ge3$. Since $p\le M<2p$, $M(M-1)=2mp$ forces $M=p$ or $p+1$, and $p=2m+1$ or $2m-1$. The former gives only two critical values; in the latter, $\gcd(m,p-1)=1$, so a nontrivial wild $p$-element has fixed roots. A $p$-cycle on a $(p+1)$-set fixes no two-subset, contradiction.

If $a\ge2$, write $m=m_0^a$ and $P=P_0^a$ (unique factorization and $p\nmid m$), so $\binom Mt=m_0P_0$. The carry bound excludes $t\ge2$ because $P_0\ge p>m\ge m_0^2>2m_0+1$. For $t=1$ the action is on $a$ coordinates each of size $L=m_0P_0$. Since $p>a$, a wild inertia $p$-group acts coordinatewise. If it is nontrivial, choose a fixed tuple (unramified roots exist in a finite fibre), vary one nontrivially acted-on coordinate, and obtain an orbit of size between $1$ and $P$ (at most $P_0$), contradiction. If all finite critical points are tame, take a finite inertia generator $\gamma$ with cycles of length $P+1$ and at least one fixed point. Its power $\gamma^{a!}$ acts coordinatewise and has nontrivial orbit length $(P+1)/\gcd(P+1,a!)>L$. Here $P=P_0^a$, $p>m_0^a$, and $P_0^{a-1}>m_0a!$ for $m_0\ge3$, $a\ge2$. Varying just a nontrivially acted-on coordinate of a fixed tuple contradicts the orbit length bound $L$. This completes the exclusions.
\end{proof}

If the monodromy contains $A_D$ for $D\ge7$, equality of the two scaled Galois closures forces affine equivalence: the two natural degree-$D$ representations of $A_D$ or $S_D$ are related by an automorphism of that group, which is induced by conjugation in $S_D$ for $D\ge7$. Their point stabilizers are conjugate. Hence the two intermediate rational function fields are isomorphic over the value field, and the induced M\"obius transformation is affine because each polynomial has a unique pole. Lemma~\ref{lem:affine} excludes all $r\ne\pm1$. When the finite critical-value set has just two elements, they are $\{v,-v\}$ and the distinct sets after scaling already distinguish the closures. By Lemma~\ref{lem:monodromy}, Theorem~\ref{thm:decomp} and Lemma~\ref{lem:smallmotion},
\begin{equation}\label{eq:wildirr}
 H_d(X)-rH_d(Z)\ \text{is absolutely irreducible if $m$ is prime or $p>m$.}
\end{equation}

\subsection{Six composite multipliers in every admissible characteristic}
For the remaining cases $m\in\{9,15,21,25,27,35\}$, $p<m$, we use a small exact certificate. Put
\begin{equation}\label{eq:critpoly}
 W_m(T)=\prod_{\zeta\in\mu_m\setminus\{1\}}(T-(\zeta-1)^m)\in\mathbb Z[T].
\end{equation}
Compute its integer coefficients by Newton identities from the power sums
\begin{equation}\label{eq:newton}
 S_j=m\sum_{i=0}^j(-1)^{m(j-i)}\binom{mj}{mi},\quad j\ge1.
\end{equation}
This follows by expanding and using the root-of-unity sum. The initial integer computation is important: Newton division must not be performed modulo a prime dividing the index. For $p\nmid m$, the multiplicities of the roots of $W_m\bmod p$ are the finite critical-value multiplicities of $H_d$ (inversion and $P$-Frobenius do not affect them). Let $W_{m,p}^{\rm red}=\sum_{i=0}^h a_iT^i$ be its monic square-free part. Its root set has scaling stabilizer of order $\gcd\{h-i:a_i\ne0\}$, by comparing coefficients of $W_{m,p}^{\rm red}(rT)$ and $r^h W_{m,p}^{\rm red}(T)$. Inverting or applying Frobenius preserves this stabilizer.
\begin{table}[htbp]
\centering
\begin{tabular}{rrrr}
\toprule
$m$ & $p<m$ with a repeated critical value & maximum multiplicity & stabilizer order\\
\midrule
15 & 11 & 3 & 8\\
21 & 13 & 5 & 2\\
25 & 11 & 2 & 2\\
27 & 19 & 4 & 2\\
35 & 11 & 2 & 2\\
35 & 13 & 3 & 2\\
35 & 29 & 4 & 2\\
\bottomrule
\end{tabular}
\caption{Exceptional multiplicities among the six composite multipliers for $3\le p<m$, $p\nmid m$. All unlisted admissible pairs have maximum multiplicity one and stabilizer order two.}\label{tab:comp}
\end{table}
The companion script \texttt{composite\_critical\_certificate.py} implements \eqref{eq:newton}, square-free factorization and the coefficient-gcd calculation, and verifies Table~\ref{tab:comp} including the unlisted pairs. In every case the maximum multiplicity is at most $p$, hence less than $3P$. Theorem~\ref{thm:decomp} proves primitivity for every $s$. Only $(m,p)=(15,11)$ has stabilizer order greater than two. For it the multiplicity-one part of $W_m\bmod p$ has degree four. A fibre containing a single critical point either gives a tame cycle of length $P+1$ fixing at least three points, or a wild inertia subgroup transitive on its $P$ moved points and fixing the rest. In the first case Jones's theorem \cite{Jones} implies $G=S_{15P}$. In the wild case, $\mu(G)\le P<D/3$, so \cite{LS} gives a direct degree check: $15P$ is not a proper power; a nonnatural action requires $P\le31$ and hence $P=11$, and the only solution $\binom Mt=165$ with $M\ge11$, $2\le t\le M/2$ is $(M,t)=(11,3)$. A nontrivial eleven-cycle fixes no three-subset, whereas the chosen wild inertia has fixed roots. Thus $G$ contains the alternating group and the affine argument applies. This proves \eqref{eq:wildirr} also for the six multipliers.

\subsection{Exclusion of square fibres and conclusion}
For any admissible odd $m\ge3$ and $r\ne0,\pm1$, \emph{no} fibre $K_r(Y)-c$ is a square over $\kbar$. To see this, let $\rho^P=r$. The derivative is $((Y+1)^m-\rho Y^m)^P$. At a finite critical point with $\zeta=(Y+1)/Y$ and $\zeta^m=\rho$, the same local expansion as \eqref{eq:local} gives index $P$ or $P+1$; the latter requires $\zeta\in\F_P^*\setminus\{1\}$. A square fibre would consist entirely of roots of multiplicity $P+1$. Then $P+1\mid mP+1$, or $m=1+w(P+1)$ with $w\ge1$. The number of required roots is $1+wP\ge P+1$, whereas at most $P-2$ eligible $\zeta$ exist. This is impossible. Lemma~\ref{lem:norm} and Proposition~\ref{prop:genus} now prove Theorem~\ref{thm:mainwild}.

\subsection{Additional odd exponent families}\label{sec:oddwild}
The methods also recover certain odd exponents $d=mP+1$ with even multiplier. We give a separate statement because the same-sign polynomial is then decomposable by symmetry, and the proof must use its centered quotient.
\begin{proposition}\label{prop:evenmult}
Let $d=mP+1$, $P=p^s$, $s\ge1$, $p$ odd, $p\nmid m$. If $m=2,4,6$, or $(m,p)=(8,5),(10,31)$, then $q>T_d$ implies $\dd_{F_{d,u}}\ge3$ for every nondegenerate $u$.
\end{proposition}
\begin{proof}
Write $H_d(X)=J((X+1/2)^2)$, of quotient degree $mP/2$. The center is a critical point of $J$ of index $(P+1)/2$, with value $2^{-m}$; the other $(m-2)/2$ critical points have indices $P$ or $P+1$ from the inverse pairs of roots of unity in \eqref{eq:local}. The derivative of $J$ has zero of multiplicity $(P-1)/2$ at the center and multiplicity $P$ at every other critical point. For $m=2$, there is only the center: any nontrivial outer critical point in a decomposition of $J$ would require a completely ramified inner map of degree a power of $p$, impossible for a separable polynomial. If the outer derivative were constant then $\deg J'=(P-1)/2$ would exceed the possible inner derivative degree (inner degree at most $P/p$). Thus $J$ is indecomposable.

For $m=4$, the two critical values of $J$ are $1/16,-1/4$, distinct except in characteristic five. In a decomposition $J=A\circ B$, some finite outer critical point must exist by the derivative-degree bound. If the two values are distinct, its inner fibre consists of a single completely ramified root; hence $p\nmid\deg B$ and $\deg B\mid2P$ imply $\deg B=2$. In characteristic five the indices at the two critical points are $E/2,E$ for $E=P+1$. An outer critical fibre containing both would have inner degree $3E/(2e_A)$, divisible by three and prime to five, impossible. The single-root case again gives inner degree two. A quadratic inner map forces reflection symmetry; the derivative has two different root multiplicities, so both roots would be fixed by the same nonidentity reflection. This is impossible.

For $m=6$ the three distinct inverse-pair representatives of $(\zeta-1)^6$ are $64,1,-27$ (including the center). Coincidences occur only at $p=7,13$, in which case $P\equiv1\pmod6$. If all three values are distinct, any outer critical fibre would give a completely ramified inner map of degree three. Its derivative has just one zero, so the remaining critical points of the composition would occur in groups of three; the actual number is three including the one inner critical point, a contradiction. At $p=7,13$, the indices are $E/2,E,E$. Any outer critical fibre has inner degree prime to $p$ (its index sum is at most $5E/2$ with integer coefficient at most five after factoring $E/2$), thus inner degree three. No critical index is divisible by three. A cubic inner polynomial can only have two simple critical points in this case, both lying above outer critical points, since their indices are too small to be indices of $J$ on their own. Each such inner critical fibre would need one double root of index $E$ in $J$ and a simple inner root of index $E/2$ in $J$. Both fibres would need the unique center, impossible. This proves primitivity for $m=2,4,6$.

For $(m,p)=(8,5)$, the distinct inverse-pair values of $(\zeta-1)^8$ have polynomial
$T^4-136T^3-32880T^2+552704T+65536$, reducing to $(T-1)^2(T^2+T+1)$; the repeated value contains the center and the order-four pair. The center and order-four pair have indices $E/2,E$, and the other two indices are $E$ for even $s$, $P$ for odd $s$. A two-point outer critical fibre would force degree divisible by three and prime to five, impossible for degree dividing $4P$. A single point forces completely ramified inner degree two or four; four divides none of the indices. A quadratic reflection must fix the center and permute the other three critical points, impossible because it has only one fixed point. Thus $J$ is primitive. For $(m,p)=(10,31)$, the inverse-pair polynomial
\[
 T^5-522T^4-587797T^3+75135226T^2+392963125T-3200000
\]
reduces to $(T-1)^2(T+6)^2(T-5)$. The first double value contains the center. The quotient index types are $(E/2,E),(E,E),(E)$. A two-point outer critical fibre forces inner degree divisible by three or two respectively and prime to 31, impossible for a divisor of $5P$. A one-point fibre forces degree five, which divides no index. In each of these arguments, the alternative of an outer constant derivative contradicts $\deg J'=(m-1)P/2-1/2>mP/4-1$. Thus both quotients are primitive.

For $m=2,4$ the finite value sets have at most two elements, so their scaling stabilizers are contained in $\{\pm1\}$. For $m=6$, the same holds in all characteristics except 19: with three distinct values a stabilizer of order three requires both nonleading, nonconstant coefficients of $T^3-38T^2-1691T+1728$ to vanish, hence $p=19$. There the center alone has inertia order $E/2$ and the other two order $E$, distinguishing the closures. In the exceptional $m=8$ case the three-value stabilizer has order three; for odd $s$, the unique tame value distinguishes it from the wild ones. For even $s$ the single tame $E$-cycle gives symmetric monodromy by Jones \cite{Jones}; its cycle type distinguishes the two single-point fibres from the mixed-index fibre. Similarly at $(10,31)$ a single tame $E$-cycle gives symmetric monodromy and the three displayed inertia types are distinct. Since symmetric group automorphisms preserve cycle type in these degrees, no nontrivial allowed scaling can preserve the closures. Lemma~\ref{lem:monodromy} proves irreducibility of $J(S)-rJ(T)$ in all the listed cases.

Every finite fibre of $H_d$ has a simple root: the bounds on the number and total multiplicities of the repeated roots just obtained give this directly (even at $m=6,p=7$, there are at most $5(P+1)<6P$ repeated-root multiplicities; at $m=4,p=5$, at most $3(P+1)<4P$). In particular every finite fibre of $J$ has a simple root. At $S=0$ choose a nonzero simple root of $J(T)=r^{-1}J(0)$, since $J(0)\ne0$, $r\ne1$, and similarly for $T=0$. The two center square classes are independent, so adjoining their roots recovers the absolutely irreducible same-sign curve. The odd-degree valuation argument following \eqref{eq:reciprocal} now supplies independent endpoint classes; Proposition~\ref{prop:genus} completes the proof.
\end{proof}

\section{Varying exponents: the mixed-branch value distribution}\label{sec:fibres}
Let $1\le k<n$, $P=p^k$, $g=\gcd(k,n)$, $Q=p^g$ and $N=n/g$. Here $d=P+1$ and $\sigma(t)=t^P$ acts on $\F_q$ with order $N$. If $N$ is even, $k/g$ is odd and $Q+1$ divides both $P+1$ and $(q-1)/2$. Formula~\eqref{eq:subgroup} gives $\dd_F\ge Q$. We henceforth suppose $N$ odd (thus $N\ge3$). Put $\tau=\sigma^{-1}$, $L=1+\sigma$, $a_0=1-r$ and $h=1/a_0=(u+1)/2$. The map $L$ is invertible over $\F_Q$, with inverse $\frac12\sum_{i=0}^{N-1}(-\sigma)^i$. Our mixed branch is
\begin{equation}\label{eq:goldK}
 K_r(y)=a_0y\sigma(y)+\sigma(y)+y+1.
\end{equation}
For $u\in\F_Q$ (equivalently $r\in\F_Q$), completing the square gives $K_r(y)=a_0(y+h)^{P+1}+1-h$. Since $\gcd(P+1,q-1)=2$, its unsigned fibres have sizes zero, one and two. For the original function the restriction to $\F_Q$ is $F_{2,u}$, because the relative degree is odd; the cited quadratic result covers $Q>125$.

The possible root counts for related binomial equations $X^{P+1}+X+a=0$ are studied in \cite{Kim}. Here we need the complete value distribution and a parametrization adapted to the character restrictions.
\begin{theorem}\label{thm:values}
For $r\notin\F_Q$, let $\nu_i$ count the values $b\in\F_q$ for which $K_r(y)=b$ has exactly $i$ roots. Then the only possibly nonzero frequencies are
\begin{equation}\label{eq:values}
 \nu_1=q/Q,\quad \nu_2=\frac{(Q-2)q+1}{2(Q-1)},\quad
 \nu_{Q+1}=\frac{q/Q-1}{Q^2-1},\quad \nu_0=q-\nu_1-\nu_2-\nu_{Q+1}.
\end{equation}
These are not the frequencies of the differential spectrum; character restrictions still have to be imposed.
\end{theorem}
\begin{proof}
Fix a root $y_0$ of a nonempty fibre. The other roots, written $y_0+t$ with $t\ne0$, are in bijection via $s=1/t$ with solutions of
\begin{equation}\label{eq:linM}
 M_{y_0}(s)=(a_0y_0+1)s+(a_0\sigma(y_0)+1)\sigma(s)=-a_0.
\end{equation}
The two coefficients cannot both vanish as $h\notin\F_Q$. The kernel has size $1$ or $Q$. If it has a nonzero element $w$, then
\begin{equation}\label{eq:Dh}
 y_0=-\frac{L^{-1}(hL(w))}{w},\qquad
 \mathcal D_h(w)=hw-L^{-1}(hL(w)),\qquad
 L(\mathcal D_h(w))=(\sigma(h)-h)\sigma(w).
\end{equation}
In particular $\mathcal D_h$ is an invertible linear map. The kernel is $w\F_Q$, and after writing $s=wz$, equation~\eqref{eq:linM} becomes $\sigma(z)-z=1/\mathcal D_h(w)$. Solvability is equivalent to trace zero to $\F_Q$. Thus exactly $(q-1)/(Q-1)$ choices of $y_0$ have a nontrivial kernel (each corresponds to a line of $w$'s), and $(q/Q-1)/(Q-1)$ of them lie in fibres of size $Q+1$. The others have size one. The remaining $y_0$ have fibres of size two because $M_{y_0}$ is invertible. Dividing the root counts by the corresponding fibre sizes proves \eqref{eq:values}.
\end{proof}
For $Q=3$ the distribution in the order $0,1,2,4$ is $((3q-1)/8,q/3,(q+1)/4,(q-3)/24)$.

\begin{proposition}\label{prop:projective}
Let $z\in\F_q\setminus\F_Q$ and
\begin{equation}\label{eq:R}
 R_h(z)=-\frac{h(\sigma(z)-z)+\tau(h)(z-\tau(z))}{\sigma(z)-\tau(z)}.
\end{equation}
The largest fibres of $K_r$ are exactly the sets
\begin{equation}\label{eq:orbit}
 \mathcal R_z=\{R_h(z)\}\cup\{R_h(1/(z+c)):c\in\F_Q\}.
\end{equation}
They are in bijection with the $\PGL_2(\F_Q)$-orbits on $\F_q\setminus\F_Q$, all of size $Q(Q^2-1)$.
\end{proposition}
\begin{proof}
In \eqref{eq:Dh} choose $w=\mathcal D_h^{-1}(1/(\sigma(z)-z))$. The $Q+1$ roots are $y_0$ and $y_c=y_0+1/(w(z+c))$, $c\in\F_Q$. Inverting the last identity of \eqref{eq:Dh} explicitly gives
\[
 w=\frac{\sigma(z)-\tau(z)}{(h-\tau(h))(\sigma(z)-z)(z-\tau(z))},\quad
 y_0+h=(h-\tau(h))\frac{z-\tau(z)}{\sigma(z)-\tau(z)}.
\]
All denominators are nonzero because the fixed field of $\sigma^2$ is $\F_Q$. It follows that $y_0=R_h(z)$ and $y_c+h=(y_0+h)(\sigma(z)+c)/(z+c)$. Substitution gives $y_c=R_h(1/(z+c))$. Conversely each large fibre gives a solution of the trace-zero equation and thus such a $z$. The affine subgroup of $\PGL_2(\F_Q)$ fixes $R_h(z)$ as a function of $z$, and the listed $Q+1$ transformations are its coset representatives. No nonidentity projective transformation fixes $z\notin\F_Q$, since its fixed point has degree at most two and $N$ is odd. Thus the orbits are free and their number equals $\nu_{Q+1}$ in \eqref{eq:values}.
\end{proof}
The root formula also gives, for any $\lambda$ and $v=y_0-\lambda$,
\begin{equation}\label{eq:productroots}
 \prod_{y\in\mathcal R_z}(y-\lambda)=v^{Q+1}+\frac{v/w^Q-v^Q/w}{z^Q-z}.
\end{equation}
This follows by multiplying the $Q$ factors using $\prod_{c\in\F_Q}(T+c)=T^Q-T$ and extends to $v=0$. In particular all roots in a fibre have the same nonzero square class after translation by $h$, as the ratio $(\sigma(z)+c)/(z+c)=(z+c)^{P-1}$ is a square. This relation alone does not force three roots with the prescribed two endpoint signs.

\subsection{The six character conditions}
Write $z=\sigma(t)$ and $B_P(t)=(t^P-t)^{P-1}$. Then \eqref{eq:R} gives
\begin{equation}\label{eq:fchars}
 f_{\infty,\lambda}(t)=R_h(\sigma(t))-\lambda=-(h+\lambda)\frac{B_P(t)-b_\lambda}{B_P(t)+1},\qquad
 b_\lambda=-\frac{\tau(h)+\lambda}{h+\lambda},\quad\lambda=0,-1.
\end{equation}
Set $f_{c,\lambda}(t)=f_{\infty,\lambda}(1/(t+c))$ for $c\in\F_Q$. All these functions are finite and nonzero at $t\notin\F_Q$: $\Nm_{q/Q}(B_P(t))=1$, whereas $\Nm_{q/Q}(b_\lambda)=-1$; the denominator $B_P(t)+1=0$ would imply $t^{P^2}=t$ outside $\F_Q$. In particular no large fibre contains the endpoints. Let $I=\{(c,\lambda):c\in\{\infty,0,1\},\lambda\in\{0,-1\}\}$ and for $S\subseteq I$ put
\begin{equation}\label{eq:sumS}
 \mathscr S_S=\sum_{t\in\F_q\setminus\F_Q}\eta\Bigl(\prod_{i\in S}f_i(t)\Bigr),\quad \varepsilon_{c,0}=-1,\quad\varepsilon_{c,-1}=1.
\end{equation}
If the six signs equal $\varepsilon$ or $-\varepsilon$, the three indicated mixed roots give three actual differential solutions, by choosing the increment square class. Denote the number of such parameters $t$ by $\mathcal T$. Expanding the indicators gives the exact identity
\begin{equation}\label{eq:moment}
 32\mathcal T=q-Q+\sum_{\substack{\varnothing\ne S\subseteq I\\ |S|\text{ even}}}\varepsilon_S\mathscr S_S,\qquad \varepsilon_S=\prod_{i\in S}\varepsilon_i.
\end{equation}
There are 31 nonempty even subsets. By sharp three-transitivity of $\PGL_2(\F_Q)$, $\mathcal T$ is also the sum over large fibres of $(m_+(b))_3+(m_-(b))_3$, where $m_\pm(b)$ count roots of the two opposite mixed signs and $(m)_3=m(m-1)(m-2)$. For $Q=3$ it equals $6A_3+24A_4$, with $A_i$ the number of four-root fibres having exactly $i$ roots of one mixed sign. We estimate \eqref{eq:moment} without an independence assumption on the signs.

\subsection{An elementary uniform-in-parameter bound for small \texorpdfstring{$k$}{k}}
The surface method below is needed near $k=n/2$. For comparison, one can already obtain a useful explicit bound from the univariate projective model. It also provides a second proof of non-APN for sufficiently small $p^k$ relative to $q$.
\begin{proposition}\label{prop:univ}
Under the hypotheses of Proposition~\ref{prop:projective}, put $D=P(P-1)$. Then
\begin{equation}\label{eq:univbound}
 32\mathcal T\ge q+1-(96D-62)\sqrt q-32(Q+1).
\end{equation}
In particular $q>9216P^2(P-1)^2$ suffices for non-APN.
\end{proposition}
\begin{proof}
The six functions in \eqref{eq:sumS} have common simple pole set $\F_{P^2}\setminus\F_P$, by $B_P+1=(t^{P^2}-t)/(t^P-t)$. Each has $D$ distinct simple zeros because $B_P'=(t^P-t)^{P-2}$ and $b_\lambda\ne0$. These zeros are disjoint from the poles. The zero sets for two distinct positions and the same label are disjoint; with distinct positions and labels they intersect in at most $P-1$ points. Indeed for $M(t)=(\alpha t+\beta)/(\gamma t+\delta)$ over $\F_P$, direct computation gives
\[
 B_P(M(t))=B_P(t)\frac{\gamma t+\delta}{\gamma t^{P^2}+\delta}.
\]
Relative transformations between distinct positions have $\gamma\ne0$. If $B_P(t)=b$ and $B_P(M(t))=b'$ with $b=b'$, one obtains $t^{P^2}=t$, impossible for $b\notin\{0,-1\}$. If $b\ne b'$, put $s=t+\delta/\gamma$ and use $t^{P^2}=(1+b)t^P-bt$; the two equations force $s^P=((b+b/b')/(1+b))s$, giving at most $P-1$ nonzero roots. At the same position, different labels have disjoint zero sets. Each function therefore has at least $(P-1)(P-2)>0$ private simple zeros. All nonempty products are nonsquares. For even $S$ the common pole orders are even, so the quadratic cover ramifies at at most $|S|D$ points. The projective Weil bound is $(|S|D-2)\sqrt q$ for its character sum. There are no rational poles or zeros outside the $Q+1$ projective boundary points, and the functions have nonzero finite values at those boundary points as well. Sum the even-subset projection over the entire projective line, then remove at most $Q+1$ admissible parameters. Since $\sum_S(|S|D-2)=96D-62$, this gives \eqref{eq:univbound}. The sufficient threshold follows because $Q\le P$.
\end{proof}
For $k$ close to $n/2$, this $O(P^4)$ threshold is too large. The following surface construction avoids dependence on $P$ in the complexity of the defining equations.

\section{A Frobenius correspondence for near-half exponents}\label{sec:cohom}
In this section $p=3$, $n$ is odd, $k=(n+1)/2$, so $Q=3$, $P=3^k$, $P^2=3q$. Write $H=h$, $V=\tau(h)$; the letters $H,V$ here are parameters, distinct from the polynomial $H_d$. They satisfy
\begin{equation}\label{eq:HV}
 H=V^P,\qquad H^P=V^3,\qquad
 b_\lambda=-\frac{V+\lambda}{H+\lambda},\quad
 \widetilde b_\lambda=b_\lambda^P=-\frac{H+\lambda}{V^3+\lambda}.
\end{equation}
All four coefficients are nonzero and different from $-1$; the two labels in each group are distinct. The six functions in \eqref{eq:fchars} have the following low-degree models on the graph $(x,y)=(t,t^P)$:
\begin{align}\label{eq:nearF}
 F_{\infty,\lambda}(x,y)&=-(H+\lambda)\frac{L_b(x,y)}{x^3-x},&
 L_b&=x^3+bx-(1+b)y,\\
 F_{c,\lambda}(x,y)&=-(H+\lambda)\frac{(x+c)D_{c,b}(x,y)}{(x^3-x)(y+c)},&
 D_{c,b}&=x^3+bx(x+c)^2-(1+b(x+c)^2)y,\notag
\end{align}
where $b=b_\lambda$ and $c=0,1$. To derive these expressions, use $B_P(t)=(t^{P^2}-t^P)/(t^P-t)=(x^3-y)/(y-x)$; under $t\mapsto1/(t+c)$ the ratio acquires the factor $(x+c)/(x^3+c)$. Simplifying the numerator and denominator gives \eqref{eq:nearF}. The factor $x+c$ in the second expression is retained.

\subsection{Square classes on a surface}
Let $F_i$ denote a function in \eqref{eq:nearF}, and let $G_i=F_i^{[P]}(y,x^3)$, where a bracketed exponent raises coefficients only. The main zero divisors of the $F_i$ are the graphs
\begin{equation}\label{eq:gi}
 A_i:\ y=g_i(x),\qquad g_{\infty,b}(x)=x+\frac{x^3-x}{1+b},\qquad
 g_{c,b}(x)=x+\frac{x^3-x}{1+b(x+c)^2}.
\end{equation}
Each $g_i$ is separable of degree three. The polynomials $L_b,D_{c,b}$ are irreducible, since they are linear in $y$ with coprime coefficients: for the latter the difference of the numerator and $x$ times the denominator is $x^3-x$, and $1+b(x+c)^2\ne0$ for $x\in\F_3$. The six graphs are distinct by their rational functions (the polynomial case, the position of the two poles, and the label distinguish them). The main divisors of the $G_i$ are
\begin{equation}\label{eq:Bi}
 B_i:\ x^3=\widetilde g_i(y),
\end{equation}
where $\widetilde g_i$ uses $\widetilde b_\lambda$. These are irreducible since they are purely inseparable base changes of separable degree-three maps. Their multiplicities are one because the numerator has nonzero $y$ derivative. No $A_i$ equals any $B_j$, for that would imply $\widetilde g_j\circ g_i(x)=x^3$, contradicting the degree $9$ of the composition. None is a horizontal or vertical line. Their separate simple zero divisors show that all twelve functions have independent square classes in $\kbar(x,y)^*/\kbar(x,y)^{*2}$.

For $S\ne\varnothing$ define $F=\prod_{i\in S}F_i$, $G=\prod_{i\in S}G_i$, and
\begin{equation}\label{eq:U}
 U_S=(\mathbb A^1\setminus\F_3)^2\setminus\bigcup_{i\in S}(A_i\cup B_i).
\end{equation}
The étale double-double cover $\mathcal X_S$ over $U_S$, given by
\begin{equation}\label{eq:cover}
 w^2=F(x,y),\qquad v^2=G(x,y),
\end{equation}
is smooth and geometrically connected. Define
\begin{equation}\label{eq:theta2}
 \Theta(x,y,w,v)=(y^{P/3},x^P,v^{P/3},w^P).
\end{equation}
For $n\ge3$, the exponents are positive powers of three. To see that this is an endomorphism of \eqref{eq:cover}, use the map $\Psi(x,y,w,v)=(y,x^3,v,w^3)$ from the cover to its $P$-coefficient twist: the two equations are preserved because $P^2=3q$. On geometric points, $\Psi\Theta=\Fr_P$, and $\Psi$ is radicial; the polynomial formulas for $\Theta$ are therefore valid on the cover. The domain \eqref{eq:U} is stable by construction. We have
\begin{equation}\label{eq:theta2iter}
 \Theta^2=\Fr_q,\qquad \Fix(\Theta)=\{(t,t^P,w,w^P):t\in\F_q\setminus\F_3,\ w\in\F_q,\ w^2=F(t,t^P)\}.
\end{equation}
In particular, the number of fixed points is $q-3+\mathscr S_S$. The second equation in \eqref{eq:cover} is necessary: without it the Frobenius correspondence need not distinguish square roots in $\F_q$ from those in an extension.

\subsection{Trace formula and weights}
We record the justification for applying the cohomological trace formula to these nonproper covers; it will also be used in higher dimension.
\begin{lemma}\label{lem:trace}
Let $X$ be a smooth connected finite étale Kummer cover of an open subset of $(\mathbb A^1)^j$ over $\F_q$. Suppose an endomorphism $T$ acts on base coordinates and square-root coordinates by a permutation followed by positive characteristic powers, preserves the open set in both directions on geometric points, and satisfies $T^j=\Fr_q$. Assume the base map extends to $(\mathbb P^1)^j$. Then
\begin{equation}\label{eq:trace}
 \#\Fix(T)=\sum_{i=0}^{2j}(-1)^i\Tr(T^*\mid H_c^i(X_{\kbar},\mathbb Q_2)).
\end{equation}
Every eigenvalue on $H_c^i$ has absolute value at most $q^{i/(2j)}$; on the Frobenius weight-$w$ subspace it has absolute value $q^{w/(2j)}$.
\end{lemma}
\begin{proof}
Normalize $(\mathbb P^1)^j$ in the function field of $X$. The endomorphism extends to this finite proper normalization, by the universal property of normalization (the base map is finite, and integral functions pull back to integral functions). The inverse image of the reduced boundary is the boundary. On the function field the pullback sends all functions to $p$-th powers over $\kbar$, since the displayed coordinates generate that field and all exponent powers are positive. On the normal compactification a rational $p$-th root of a regular function is regular, by integrality. Hence the pullback of the ideal of any reduced invariant boundary is contained in its $p$-th power, and the same applies at each fixed point. Apply the proper Lefschetz--Verdier trace formula to the extension by zero of the constant sheaf. The contraction theorem of Varshavsky \cite[Theorem~2.1.3]{Var} gives zero local terms on the boundary. Interior points have local term one (the graph is transverse there, since the differential of the endomorphism is zero and the open cover is smooth). This proves \eqref{eq:trace}. The eigenvalue bounds follow from Deligne's weights \cite{Deligne} and $(T^*)^j=\Fr_q^*$; the weight filtration is preserved because the two operators commute.
\end{proof}
For \eqref{eq:cover}, the four deck characters are indexed by $(0,0),(1,0),(0,1),(1,1)$. The map $\Theta$ exchanges the two middle character spaces, which therefore contribute zero trace. The trivial space contributes the base fixed-point count $q-3$. The last character is the rank-one Kummer sheaf $\mathcal L_S$ associated with $FG$. Thus
\begin{equation}\label{eq:sheaftrace}
 \mathscr S_S=\sum_i(-1)^i\Tr(\Theta^*\mid H_c^i(U_S,\mathcal L_S)).
\end{equation}
All cohomology in this paper is geometric, with $\mathbb Q_2$ coefficients. The notation for the endomorphism on the sheaf is the one induced from the deck-character decomposition, including its action on the square-root coordinate. Artin vanishing for the smooth affine surface and Poincaré duality give $H_c^0=H_c^1=0$; nontrivial geometric monodromy gives $H_c^4=0$. Hence only $H_c^2,H_c^3$ contribute.

\subsection{A weight-three bound via hyperelliptic two-torsion}\label{sec:weights}
We now restrict to the even nonempty subsets in \eqref{eq:moment}, writing $s_S=|S|$. The denominators of $FG$ contribute only squares: the common factors occur $s_S$ times, and for each reciprocal root the two residual factors give $(x+c)/(x^3+c)=(x+c)^{-2}$. Modulo squares and constants the defining function is the product of the $2s_S$ main divisor polynomials. In the geometric generic fibre of $U_S\to\mathbb A^1_x$, the double cover of the $y$-line thus has $4s_S$ distinct branch points, one from each $A_i$ and three from each $B_i$. It is unramified at infinity. Its smooth projective completion $C$ has genus $2s_S-1$. Besides the branch points, at most four punctures (the three horizontal lines and infinity) can contribute to the open-fibre cohomology. The Galois orbits of branch points over $K=\kbar(x)$ have sizes $1,\ldots,1,3,\ldots,3$, with $s_S$ of each.

For the Jacobian $J$ of $C$, the two-torsion is the even-subset module of its branch set $\Omega$, modulo complements:
\begin{equation}\label{eq:J2}
 J[2]=\ker(\F_2^\Omega\xrightarrow{\sum}\F_2)/\langle\mathbf1\rangle.
\end{equation}
This standard identification is Galois equivariant and its alternating pairing is induced by the dot product. Because there is a fixed branch point, an invariant class has an invariant representative (the difference cannot be $\mathbf1$ at the fixed coordinate). Since all orbits have odd size, the invariant space has dimension $2s_S-2$. Invariants in the $2$-adic Tate lattice form a saturated sublattice, so the dimension of rational invariants is no greater than that of the invariant reduction modulo two.

To relate this to the surface, shrink the base curve until the projective branch cover is smooth and the direct images of the punctured fibre are lisse. The geometric fibre character is nontrivial, so $R^0\pi_*\mathcal L_S=0$. Restriction from the smooth original surface to this smaller open set is injective on $H^1$ (the localization sequence and purity, or surjectivity on étale fundamental groups). Leray therefore injects $H^1(U_S,\mathcal L_S)$ into the invariant space of the punctured fibre. This injection is compatible with weights: specialize the resulting constant subrepresentation to a good fibre over a finite extension of $\F_q$; its weight-one part lands in the projective-curve part by the open-curve localization sequence, whose other part is of weight two. The invariants of the projective-curve part are bounded by \eqref{eq:J2}; the punctures contribute at most four dimensions in weight two. By duality the weights in $H_c^3$ are three and two. Put
\begin{equation}\label{eq:Bweight}
 B_S=\dim\operatorname{Gr}_3^W H_c^3(U_S,\mathcal L_S).
\end{equation}
We have $B_S\le2s_S-2$, and $\dim\operatorname{Gr}_2^W H_c^3\le4$. The rank-one sheaf has finite monodromy of order two, prime to the characteristic. The tame Euler characteristic formula \cite{Illusie} gives $\chi_c(U_S,\mathcal L_S)=\chi_c(U_S)$ (one may use a normal-crossing compactification of the smooth surface). If $E_S$ bounds this Euler characteristic above, then $\dim H_c^2\le E_S+B_S+4$. Lemma~\ref{lem:trace} and \eqref{eq:sheaftrace} give the useful bound
\begin{equation}\label{eq:weightsbound}
 |\mathscr S_S|\le B_Sq^{3/4}+(E_S+B_S+8)\sqrt q.
\end{equation}

\subsection{Exact intersection budgets}\label{sec:intersections}
All the maps in \eqref{eq:gi} fix $\mathbb P^1(\F_3)$; the reciprocal-position maps are conjugates of $g_{\infty,b}$ by $M_c(x)=1/(x+c)$. For the six functions, the position is $\infty,0,1$ and the label is $\lambda=0,-1$. Conjugating simultaneously by an element of $\PGL_2(\F_3)$ brings any pair of distinct positions to the basic and zero reciprocal positions. Indeed the three positions represent three of the four points of the projective line; its projective group is doubly transitive, and conjugating by an affine map in the basic position leaves $g_{\infty,b}$ unchanged. The same conjugation preserves the equation $x^3=\widetilde g(y)$.

Let $U_0=(\mathbb A^1\setminus\F_3)^2$, so $\chi_c(U_0)=4$. A basic graph has Euler characteristic one before deleting the nine points lying over the three horizontal levels (these include its three vertical boundary points). A reciprocal graph has Euler characteristic $-1$ before deleting seven such points: the level $-c$ has one geometric preimage, and the other two levels each have three. The inverse graphs have identical Euler characteristics by purely inseparable base change. Thus each of $A_i\cap U_0,B_i\cap U_0$ has Euler characteristic $-8$.

For same-group pairs outside the boundary, equality of maps of different positions reduces to
\begin{equation}\label{eq:samegroup}
 x^2=b/b',
\end{equation}
by equating the denominators in \eqref{eq:gi} and canceling $x^3-x$. If the labels coincide there are no such points, and there are also none for different labels at the same position. For cross-group pairs, take the first map to be basic, put $D=x^3-x$, $A=1+b$, $y=x+D/A$, and use $y^3-y=bD/A+D^3/A^3$. At the same position the equation $\widetilde g(y)=x^3$ gives
\begin{equation}\label{eq:diagcross}
 D^2=bb'(1+b)^2.
\end{equation}
For distinct positions with the second reciprocal at zero it gives
\begin{equation}\label{eq:offcross}
 (z-1)^2=bb'(z+b)^2,\qquad z=x^2.
\end{equation}
These give at most six and four points respectively. All these estimates refer to distinct geometric points, not intersection multiplicities.

For $S$ let $s_c$ count its labels at position $c$, put $T_S=\sum_c s_c^2$, and let $L_S$ count its unordered pairs differing in both position and label. Euler characteristic of a union of curves is the sum of their Euler characteristics minus $\sum_x(m_x-1)$, where $m_x$ is the number of components through $x$. The latter is bounded by the number of pair intersections. Hence
\begin{equation}\label{eq:Es}
 E_S=4+16s_S+4L_S+4s_S^2+2T_S
\end{equation}
is an upper bound on $\chi_c(U_S)$. The entire budget is small enough to compute directly, without a general Betti bound:
\begin{table}[htbp]
\centering
\begin{tabular}{rrrr}
\toprule
$s_S$ & number of subsets & $\sum E_S$ & $\sum(2s_S-2)$\\
\midrule
2 & 15 & 876 & 30\\
4 & 15 & 2316 & 90\\
6 & 1 & 292 & 10\\
\midrule
Total &31&3484&130\\
\bottomrule
\end{tabular}
\caption{Euler and weight-three budgets for the six-character projection. The square-root baseline is $3484+31\cdot8=3732$.}\label{tab:budgets}
\end{table}
Combining \eqref{eq:moment}, \eqref{eq:weightsbound} and Table~\ref{tab:budgets}, with $B=\sum_S B_S\le130$, yields
\begin{equation}\label{eq:mainbound}
 32\mathcal T\ge q-3-Bq^{3/4}-(3732+B)\sqrt q.
\end{equation}
At $q=3^{19}$ the right side is positive even for $B=130$, and it remains positive for all larger $q$ (divide by $\sqrt q$ and put $t=q^{1/4}$). For $q=3^{15}$ it is positive when $B=0$. The next section proves this stronger statement for parameters of degree greater than seven.

\section{Local monodromy and low-degree collision certificates}\label{sec:collision}
\subsection{A mod-four criterion}
Retain the generic hyperelliptic curve and its branch-orbit notation from Section~\ref{sec:weights}. A class of $J[2]^{G_K}$ is represented by one binary colour for each $A_i$ and each $B_i$; the sum of the colours is zero and the all-one vector is factored out. We use the following local observation to eliminate lifts to $J[4]^{G_K}$.
\begin{lemma}\label{lem:collision}
Suppose a fibre over $x=x_0$ has only disjoint two-point collisions of branch points, each transverse, with no additional quadratic twist. Then any element of $J[2]^{G_K}$ admitting an invariant lift to $J[4]$ has equal colours on the two orbits meeting in each collision. Consequently, if the graph of such orbit-pair relations is connected, $(V_2J)^{G_K}=0$ and $B_S=0$.
\end{lemma}
\begin{proof}
The local Picard--Lefschetz action for two individually marked branch points with difference of order one is the square of a transvection (the double cover has a node with smoothing parameter of order two). The action on $J[4]$ is $v\mapsto v+2\langle v,\delta\rangle\delta$, where $\delta$ reduces to the two-element class in \eqref{eq:J2}. This is the usual tame nodal monodromy formula for hyperelliptic covers in odd characteristic; disjoint nodes give commuting transformations (cf. \cite{SGA7,Yelton}). For several disjoint pairs the product modulo four is the sum of these transvection terms. In the present application at most $s_S$ pairs occur among $4s_S$ points; their pair classes are linearly independent modulo the all-one vector because at least one branch point remains unpaired. Invariance thus forces each pairing to be zero. The dot-product pairing in \eqref{eq:J2} gives equality of colours. In a connected graph all colours are equal, so the class is zero. The image of invariant four-torsion in two-torsion contains the reduction of the invariant Tate lattice, which is saturated; if the image is zero, the rational invariant space is zero. The weight comparison of Section~\ref{sec:weights} then gives $B_S=0$.
\end{proof}
More generally, if there are $c$ connected components, the bound is $c-1$ when all components have even cardinality, and $c-2$ otherwise, by the parity condition. This does not require the full local monodromy group to be computed.

For our surfaces, a cross-group intersection in $U_0$ with no same-group intersections anywhere over the same $x$ satisfies the hypotheses. Indeed the derivatives of the basic maps are nonzero constants, and those of the reciprocal maps are
\begin{equation}
 g_{c,b}'(x)=\frac{b(1+b)(x+c)^4}{(1+b(x+c)^2)^2}.
\end{equation}
At a finite cross intersection, the derivative of $\widetilde g_j(g_i(x))-x^3$ is the product of two nonzero derivatives, so the collision is transverse. The inverse roots are unramified over $x_0$ outside $\F_3$. All the points can be marked over the strict Henselization. If another forward root is at infinity, take a local projective coordinate avoiding all branch points; the main factors are primitive homogeneous polynomials in the fibre coordinate, and the product of even-subset denominators is a square. The leading coefficient after this coordinate change is a unit, so there is no extra quadratic twist. This also shows why the criterion allows several disjoint cross-group collisions over the same $x$: it does not require an isolated single collision if all pairs are disjoint.

\subsection{A common obstruction to same-group coincidences}
For $x\notin\mathbb P^1(\F_3)$ introduce the projective invariant
\begin{equation}\label{eq:inv}
 \mathcal I(x)=\frac{(x^9-x)^4}{(x^3-x)^{10}}=\frac{((x^3-x)^2+1)^4}{(x^3-x)^6},\qquad
 I(z)=\frac{((z+1)(z^2+1))^4}{z^3(z-1)^6},
\end{equation}
so $\mathcal I(x)=I(x^2)$. Invariance under $\PGL_2(\F_3)$ follows from $M(x)^3-M(x)=(\det M)(x^3-x)/(cx+d)^4$ and the analogous formula with ninth powers and exponent ten; $I(z^{-1})=I(z)$.
Let
\begin{equation}\label{eq:AandB}
 A=V(H-1),\quad B=H(V-1),\quad r_0=A/B=b_0/b_{-1}.
\end{equation}
By \eqref{eq:samegroup}, every same-group forward coincidence at $x$ outside the boundary requires $\mathcal I(x)=I(r_0)$. The inverse group has the same necessary condition: if $y^2=\widetilde b_0/\widetilde b_{-1}$ in normalized coordinates, substitution gives $g_{\infty,\widetilde b_0}(y)^2=r_0^{-3}$. Since $x^3=\widetilde g(y)$, $\mathcal I(x)^3=I(r_0)^3$, hence equality. Exchanging labels uses $I(z^{-1})=I(z)$. Thus a cross collision at $x$ satisfying
\begin{equation}\label{eq:good}
 \mathcal I(x)\ne I(r_0)
\end{equation}
provides an edge of Lemma~\ref{lem:collision} for every subset containing its two indices. This statement applies even if some other cross-group collisions are present over the same $x$.

\subsection{Explicit polynomial certificates}\label{sec:certpoly}
For clarity we give the exact polynomial inputs to all resultants, rather than a list of unevaluated large-field character sums. All computations in this subsection are in $\F_3[H,V]$. For a polynomial $f$ let $\operatorname{strip}(f)$ be its monic associate after removing all factors from the list
\begin{equation}\label{eq:strip}
 H,\ V,\ H-1,\ V-1,\ H-V,\ H-V^3,\ H^3-V.
\end{equation}
None vanishes at an actual parameter of degree greater than seven satisfying \eqref{eq:HV}; the last two equalities would force the degree of $V$ to divide $\gcd(n,k-1)$ or $\gcd(n,k+1)$ respectively, both at most three. Equivalently, in $H=V^{3^k}$, $H=V^3$ forces a fixed point of the $(k-1)$-st Frobenius and $H^3=V$ forces a fixed point of the $(k+1)$-st. Also $V=0,1$ or $H=V$ is excluded by nondegeneracy. For any polynomial $f$ over $\F_3$, $f(H,V)=0$ implies $f(V^3,H)=0$ by applying $P$-Frobenius. Hence the degree of a nonzero resultant in $V$ and, more importantly, its irreducible factor degrees bound the possible exceptional parameter degrees. Denote the conjugate polynomial $f(V^3,H)$ by $f^\star$.

Use the homogeneous numerator and denominator
\begin{equation}\label{eq:homI}
 J(A,B)=((A+B)(A^2+B^2))^4,\qquad K(A,B)=A^3(A-B)^6B^3,
\end{equation}
so $I(A/B)=J/K$; throughout the following calculations $J,K$ mean these evaluations at \eqref{eq:AandB}.
\paragraph{Matching position and label.}
For label $0$, equation~\eqref{eq:diagcross} becomes $(x^3-x)^2=C/D_0$ with $C=(H-V)^2$, $D_0=H^2V^2$. Its six distinct roots are outside $\F_3$. Condition \eqref{eq:good} fails for all only if
\begin{equation}\label{eq:diagcert}
 f_{\rm d}=\operatorname{strip}\big((C+D_0)^4K-C^3D_0J\big)=0.
\end{equation}
The polynomial has bidegree $(8,8)$ and the resultant $\Res_H(f_{\rm d},f_{\rm d}^\star)$ is nonzero of degree $248$, with all irreducible factors of degree at most seven. For label $-1$, replace $(H,V)$ by $(1-H,1-V)$; this preserves the actual parameter relation and its degree.

\paragraph{Distinct positions, same label.}
For label $0$, $bb'=1/V^2$. The two candidates in \eqref{eq:offcross} are $z=r_0$ and $z_2=V(H+1)/(H(V+1))$. The latter is finite, nonzero and not one for actual parameters of degree greater than seven. Taking $A_2=V(H+1)$ and $B_2=H(V+1)$, failure of \eqref{eq:good} there implies
\begin{equation}\label{eq:samecert}
 f_{\rm s}=\operatorname{strip}\big(J(A_2,B_2)K-JK(A_2,B_2)\big)=0.
\end{equation}
Its bidegree is $(11,11)$ and its resultant with its conjugate has degree $473$, again with irreducible factor degrees at most seven. The other label follows by the same involution.

\paragraph{Distinct positions, distinct labels.}
For $b=b_0$, $b'=\widetilde b_{-1}$, one has $bb'=r_0/(V-1)^2$. In the quadratic algebra with $W^2=AB$, the candidates are
\begin{equation}\label{eq:crosscand}
 z_\pm=(B^2\mp VW)/(B^2\mp HW).
\end{equation}
A zero or infinite candidate is ruled out by the last two resultants of Table~\ref{tab:resultants}; a candidate equal to one forces $H=V$. A pole of the reciprocal map cannot be a cross intersection satisfying \eqref{eq:offcross}: its pole would require $1+b'y^2=0$ and then the unsimplified equation forces $y^3-y=0$, incompatible with $b'\ne-1$. Likewise an allowed candidate cannot give $y\in\F_3$, since $x^3=\widetilde g(y)$ then forces $x\in\F_3$. These observations justify using the cleared equations without adding spurious edges. If both candidates fail \eqref{eq:good}, write
\begin{equation}\label{eq:quadalg}
 KJ(B^2-VW,B^2-HW)-JK(B^2-VW,B^2-HW)=f_0+W f_1.
\end{equation}
Both $f_0,f_1$ vanish at the parameter, since both signs of $W$ are available and $W\ne0$. Strip each of the two coefficient polynomials. Their gcd is the monic associate of
\begin{equation}\label{eq:gcert}
 G(H,V)=H^4(V^3-1)-(H-1)V^4.
\end{equation}
The common-factor case is controlled by $\Res_H(G,G^\star)$. For the remainder set $f_i^*=\operatorname{strip}(f_i)/G$ and use $\Res_H(f_0^*,f_1^*)$ (constant normalizations are immaterial). Exchanging the labels is the involution above. The degenerate zero and infinite candidates are tested by stripping $B^4-ABV^2$ and $B^4-ABH^2$ and taking the same conjugate resultants.

\begin{table}[htbp]
\centering
\begin{tabular}{lrr}
\toprule
Resultant type & degree in $V$ & upper bound on factor degree\\
\midrule
Matching position and label \eqref{eq:diagcert} & 248 & 7\\
Distinct positions, same label \eqref{eq:samecert} & 473 & 7\\
Distinct labels: common factor \eqref{eq:gcert} &60&7\\
Distinct labels: remaining intersection &95&2\\
Zero candidate &36&3\\
Infinite candidate &12&3\\
\bottomrule
\end{tabular}
\caption{Exact resultant and irreducible-factor checks over $\F_3$. Every resultant is nonzero.}\label{tab:resultants}
\end{table}
Table~\ref{tab:resultants}, including the gcd in \eqref{eq:gcert}, is verified by \texttt{nearhalf\_collision\_certificate.py}. The script works in a polynomial ring over $\F_3$, reduces products in the quadratic algebra by $W^2=AB$, and factors the univariate resultants. It also independently enumerates the 31 even subsets in Table~\ref{tab:budgets}. No loop over the field $\F_{3^{17}}$ is needed. All factor-degree assertions in the script are exact. The proof uses only the implication from the relevant vanishing conditions to the resultant roots, not their converse.

\begin{proposition}\label{prop:zeroB}
For an actual parameter of degree $[\F_3(u):\F_3]>7$, all the weight-three spaces in \eqref{eq:Bweight} for the 31 even subsets vanish.
\end{proposition}
\begin{proof}
The degree of $V=\tau((u+1)/2)$ is the same as that of $u$. None of the resultant conditions can occur by Table~\ref{tab:resultants}. We have every matching edge $A_i-B_i$ and all edges $A_i-B_j$ for distinct positions. These suffice for connectedness whenever $S$ contains two distinct positions: contract the matching edges, obtaining a complete multipartite graph on its indices. If the entire subset is at one position, it has exactly two labels. There is no same-group coincidence away from the boundary for those two graphs. Equation~\eqref{eq:diagcross} then supplies all four cross edges, with transverse intersections; the disjoint-pair argument applies. Lemma~\ref{lem:collision} proves the claim.
\end{proof}
Combining with \eqref{eq:mainbound}, $32\mathcal T\ge q-3-3732\sqrt q$ in this parameter layer. We spell out the range split to make the exhaustion of all odd $n$ explicit. If $n\ge19$, the bound \eqref{eq:mainbound} is positive already with the uniform estimate $B\le130$, so every nondegenerate parameter is covered, regardless of its degree over $\F_3$. If $n=17$, then $n$ is prime and every nondegenerate parameter has degree $17$ (the degree-one elements are precisely the excluded elements of $\F_3$); Proposition~\ref{prop:zeroB} therefore gives $B=0$. If $n=15$, the degree-$15$ parameters are covered in the same way, and the only remaining possible degrees are $3$ and $5$, which are treated in Section~\ref{sec:finite}. Finally, the six odd degrees $n=3,5,7,9,11,13$ are covered by the finite certificates in that section. Thus these cases exhaust all odd $n\ge3$.

\section{Finite certificates and completion of the classification}\label{sec:finite}
The computations in this section are not used to infer an asymptotic statement. They cover precisely the finite ranges left by the preceding estimates. Since $n$ is odd, the two exponents in Theorem~\ref{thm:half} are related by
\begin{equation}\label{eq:frobequiv}
 F_{3^k+1,u}(x)^{3^{n-k}}=F_{3^{n-k}+1,u^{3^{n-k}}}(x),
\end{equation}
which preserves differential uniformity. It suffices to treat $k=(n+1)/2$; the small-field exceptional parameter condition is also Frobenius invariant.

\subsection{Proper-subfield parameters at \texorpdfstring{$n=15$}{n=15}}
There are $14\,348\,640$ parameters of degree 15, already covered by Proposition~\ref{prop:zeroB}. The remaining nondegenerate parameters have degrees three and five, since the proper divisors of 15 are $1,3,5$ and the degree-one elements are excluded. There are respectively 24 and 240 such parameters. For the degree-five layer, restricting to $\F_{243}$ preserves the quadratic character and replaces $k=8$ by $3$ modulo five. The calculation of all 240 parameters at $n=5$ below gives three-solution witnesses in this subfield, which lift to $\F_{3^{15}}$. For degree three a subfield restriction alone would be insufficient because APN examples exist in $\F_{27}$. We construct three actual mixed roots in $\F_{3^{15}}$ via Proposition~\ref{prop:projective}, then evaluate the original differential equation exactly.

The script \texttt{nearhalf\_subfield\_witnesses.py} independently verifies an irreducible degree-15 modulus, constructs the 24 distinct nondegenerate elements of the order-26 subfield multiplicative group, and searches over the projective parameters with a fixed seed. Every reported triple is checked by the original formula \eqref{eq:F}; the search stops at a witness, never at a statistical conclusion. All 24 parameters succeed, with at most 99 trials each. Their static witnesses are supplied in \texttt{subfield27\_n15.csv}; \texttt{replay\_subfield27.py} verifies all 24 without a search using independent polynomial-coefficient multiplication and reduction. The search script also verifies all 240 degree-five parameters directly using the two increment square classes. The modulus used for degree 15 is
\[
 T^{15}+2T^{14}+T^{13}+T^{11}+T^9+T^6+2T^4+T^3+T+2.
\]
This proves the full range $n\ge15$ in Theorem~\ref{thm:half}.

\subsection{Search and independent replay for the six small degrees}
For $n=3,5,7,9,11,13$ we use a faster three-branch construction, not necessarily three roots of the same mixed fibre. With $L(x)=x^P+x$, select $y$ with $\eta(y)\eta(y+1)=-1$, put $b=K_r(y)$ and
\begin{equation}\label{eq:search}
 x=L^{-1}(b-1),\qquad z=L^{-1}(r^{-1}b-1),\qquad \epsilon=\eta(y+1).
\end{equation}
If $\eta(x)=\eta(x+1)=\epsilon$ and $\eta(z)=\eta(z+1)=-\epsilon$, the three inputs $ax,ay,az$ for an increment of sign $\epsilon$ give a witness by \eqref{eq:three}. The linearized inverse is a table lookup. A deterministic shuffle (fixed seed) is used to order the candidate $y$'s, with a complete differential-table fallback if the search fails. For $q\equiv3\pmod4$, increments $1,-1$ represent the two square classes; all increments of the same class are equivalent by scaling input and output in the normalized derivative. Thus the fallback determines whether a triple exists. The independent verifier tests every increment at $q=27$ for the parameters marked APN.

The search and replay programs are separate C++17 implementations. The search uses packed coefficient bitplanes; the verifier uses ternary-chunk addition and independent multiplicative tables. A full orbit of the residue class of $T$ through all $q-1$ nonzero encodings certifies that the selected modulus defines a field and that $T$ is primitive. The verifier does not use the search's sign projection or its inverse tables. For each non-APN parameter it reads a tuple $(a,x_1,x_2,x_3,b)$, checks $a\ne0$ and distinctness of the three inputs, and checks
\begin{equation}\label{eq:replay}
 F_{3^k+1,u}(x_i+a)-F_{3^k+1,u}(x_i)=b,\qquad i=1,2,3.
\end{equation}
It checks the exact record count, field bounds and end of file. A zero-increment record is allowed only at $q=27$, where exhaustive verification requires differential uniformity two. Table~\ref{tab:finite} gives the complete counts; Table~\ref{tab:field} gives the field encodings. All supplied certificates were replayed independently.

\begin{table}[htbp]
\centering
\begin{tabular}{rrrrr}
\toprule
$n$ & $q$ & nondegenerate parameters & verified triples & APN parameters\\
\midrule
3 & 27 &24&18&6\\
5 &243&240&240&0\\
7 &2187&2184&2184&0\\
9 &19683&19680&19680&0\\
11&177147&177144&177144&0\\
13&1594323&1594320&1594320&0\\
\midrule
Total & &1793592&1793586&6\\
\bottomrule
\end{tabular}
\caption{Complete finite APN classification for the near-half exponent. Each non-APN entry represents an individually replayed three-solution witness.}\label{tab:finite}
\end{table}
\begin{table}[htbp]
\centering
\begin{tabular}{rrrrr}
\toprule
$n$ & $k$ & modulus (low-coefficient code)& fast successes & maximum trials\\
\midrule
3&2&7&12&13\\
5&3&7&240&102\\
7&4&16&2184&112\\
9&5&64&19680&182\\
11&6&16&177144&177\\
13&7&7&1594320&217\\
\bottomrule
\end{tabular}
\caption{Field moduli and search statistics. Code $c$ represents $\sum_{j=0}^{n-1}(\lfloor c/3^j\rfloor\bmod3)T^j$; the monic modulus is $T^n$ plus this polynomial. The remaining 12 parameters at $n=3$ enter the fallback, six of which are APN.}\label{tab:field}
\end{table}

For $n=3$ the field is $\F_3(\alpha)$ with $\alpha^3+2\alpha+1=0$. The APN codes are exactly $3,4,5,6,7,8$, or
\[
 \{\alpha,\alpha+1,\alpha-1,-\alpha,-\alpha+1,-\alpha-1\}.
\]
Since $\alpha^3-\alpha=-1$ and the kernel of $u\mapsto u^3-u$ is $\F_3$, this is precisely $u^3-u\in\{1,-1\}$. Among the 24 nondegenerate parameters, the numbers with $\dd=2,3,4$ are respectively $6,6,12$. Combining Table~\ref{tab:finite} with Section~\ref{sec:collision} and the degree-15 subfield certificates proves Theorem~\ref{thm:half}.

\section{General rational slopes of varying exponents}\label{sec:slopes}
We now prove Theorem~\ref{thm:slopes}, retaining the distinction between fixed arithmetic slope data and a uniform bound for arbitrary $k/n$. A negative $a$ can be reduced to a positive one by \eqref{eq:frobequiv} (replace $k$ by $n-k$ and $b$ by $j-b$). Thus assume $a>0$, $jk=bn+a$, $R=p^a$ and $P^j=Rq^b$. In particular $g=\gcd(k,n)$ divides $a$, so $Q\le R$. The coefficients $b_\lambda$ in \eqref{eq:fchars} remain nonzero and different from $-1$.

\subsection{A cyclic model and its independent square classes}
For $j\ge3$ introduce $x_i=t^{P^i}$, $0\le i<j$, and the purely inseparable cyclic map
\begin{equation}\label{eq:Phi}
 \Phi(x_0,\ldots,x_{j-1})=(x_1,\ldots,x_{j-1},x_0^R).
\end{equation}
Its $j$-th iterate is the coordinatewise $R$-power. The basic function $B_P$ in \eqref{eq:fchars} is represented by $(x_2-x_1)/(x_1-x_0)$. Writing $(x,y,z)=(x_0,x_1,x_2)$, the rational functions for the basic and reciprocal roots are
\begin{align}\label{eq:highF}
 F_{\infty,\lambda}&=-(h+\lambda)\frac{z+b_\lambda x-(1+b_\lambda)y}{z-x},\\
 F_{c,\lambda}&=-(h+\lambda)\frac{(z-y)(x+c)-b_\lambda(y-x)(z+c)}{(z-x)(y+c)},\qquad c\in\F_Q.\notag
\end{align}
For $j=2$ use $z=x^R$ in this expression. The general-dimensional model therefore involves only consecutive triples of coordinates. All $2(Q+1)$ functions can be used, or just the six in \eqref{eq:sumS}.

For a fixed position and label, let $F_i$ be a function of \eqref{eq:highF} and set $F_i^{(v)}=F_i^{[P^v]}\circ\Phi^v$ for $0\le v<j$. We claim all the square classes $[F_i^{(v)}]$ are independent. For $j\ge3$ the main numerators are the linear form $z+b x-(1+b)y$ and, after translating all three coordinates by $c$,
\[
 (1+b)XZ-XY-bYZ.
\]
The latter is irreducible because it is linear in $Y$ and its coefficients $X+bZ$ and $(1+b)XZ$ are coprime. All these numerators have different supports or coefficients: the quadratic leading part determines $b$, and the linear part then determines $c$. The main numerators depend genuinely on all three variables; denominator factors depend on at most two. Purely inseparable cyclic pullback preserves irreducible support and odd multiplicity. In fact the multiplicity is one, because at each of the $j$ shifts at least one of the three variables is unraised and occurs with nonzero linear coefficient. For $j\ge4$ the consecutive three-variable support sets are distinct; for $j=3$ their multidegrees are $(1,1,1),(R,1,1),(R,R,1)$. This distinguishes all cyclic main divisors and proves the claim.

For $j=2$, $z=x^R$ and the basic graphs are $y=g_{\infty,b}(x)=(x^R+bx)/(1+b)$. The reciprocal ones are $y=g_{c,b}(x)=(x^R+bx(x+c)^{R-1})/(1+b(x+c)^{R-1})$. Their coefficients are coprime, since a common root would lie in $\F_R$, where the denominator is $1$ or $1+b$. The graphs are distinct: the monic denominators distinguish the position by their $x^{R-2}$ coefficient and then the label by their constant difference. They have degree $R$ as rational maps. Their shifted graphs $x^R=\widetilde g(y)$ are irreducible by inseparable base change (the maps are separable), with odd multiplicity. An original and shifted graph could coincide only if $x^R=\widetilde g(g(x))$, contradicting the degree $R^2$ of the composition. Thus the claim holds for $j=2$ as well.

For any nonempty subset $S$ of the desired sign functions put $F^{(v)}=\prod_{i\in S}F_i^{(v)}$. The cover $w_v^2=F^{(v)}(\mathbf x)$, $0\le v<j$, is geometrically irreducible by the claim. Take the base $U$ to be the complement of the cyclic translates of the main numerators, denominators and the coordinate differences needed for \eqref{eq:highF}. This can be taken to be a principal affine open stable under the cyclic correspondence and its induced Frobenius endomorphisms. On the actual graph all excluded factors are nonzero for $t\notin\F_Q$ by \eqref{eq:fchars} and the odd order of $\sigma$. Conversely $t\in\F_Q$ is excluded by a coordinate difference.

\subsection{A genuine algebraic root of Frobenius}
The map $\Psi$ from the cover to its $P$-coefficient twist cyclically shifts $\mathbf x$ by \eqref{eq:Phi} and $\mathbf w$ by the same rule. The last shifted equation is preserved since $P^j=Rq^b$ and all coefficients are in $\F_q$. For sufficiently large $n$ we have $k>a$. As in \eqref{eq:theta2}, the map $\Theta$ is the inverse cyclic shift followed by powers $p^k$ except at the wrap-around coordinate where the power is $p^{k-a}$. It is an algebraic self-map of the cover and satisfies $\Psi\Theta=\Fr_P$ and $\Theta^j=\Fr_{q^b}$.

Choose $e$ with $1\le e<j$, $be\equiv1\pmod j$, and put $f=(be-1)/j$. The formal expression $\widetilde\Theta=\Theta^e\Fr_q^{-f}$ actually has positive coordinate exponents: its two powers are
\begin{equation}\label{eq:positive}
 p^{A_0},\quad p^{B_0},\qquad A_0=(n+ea)/j,\quad B_0=(n-(j-e)a)/j.
\end{equation}
Here $A_0,B_0$ are integers, positive for $n>(j-e)a$. Explicitly, the $i$-th new coordinate is $x_{i-e}^{p^{A_0}}$ when $i\ge e$ and $x_{i-e+j}^{p^{B_0}}$ otherwise; the same rule holds for $w_i$. The relation $\Fr_q^f\widetilde\Theta=\Theta^e$ and invariance of the defining equations over $\F_q$ prove that these formulas are endomorphisms of the cover. There are no negative Frobenius powers in the resulting maps. Moreover
\begin{equation}\label{eq:itergen}
 \widetilde\Theta^j=\Fr_q,\qquad \widetilde\Theta^b=\Theta,\qquad
 \Fix(\widetilde\Theta)=\Fix(\Theta)\cap X(\F_q).
\end{equation}
The last equality follows from the first two and the Bezout relation; it is essential when $b>1$, because $\Theta$ alone can have extra fixed points over $\F_{q^b}$. These fixed points over $\F_q$ have coordinates $x_i=t^{P^i}$, $w_i=w_0^{P^i}$, with $t,w_0\in\F_q$ and $w_0^2=F^{(0)}(\mathbf x)$. Their number is $q-Q+\mathscr S_S$, with the obvious extension of \eqref{eq:sumS} to the chosen subset.

Applying Lemma~\ref{lem:trace}, all deck-character summands with nonconstant binary index vectors have zero trace: $\widetilde\Theta$ permutes these vectors by an $e$-shift, a full cycle since $\gcd(e,j)=1$. The trivial character contributes $q-Q$. The only other contributing character is the rank-one Kummer layer $\mathcal L_{\mathbf1}$ associated to $\prod_vF^{(v)}$. In particular
\begin{equation}\label{eq:hightrace}
 \mathscr S_S=\sum_i(-1)^i\Tr(\widetilde\Theta^*\mid H_c^i(U,\mathcal L_{\mathbf1})),\qquad
 |\mathscr S_S|\le C(R,j)q^{1-1/(2j)}.
\end{equation}
The top compact cohomology vanishes since the layer is geometrically nontrivial. For fixed $R,j$, the constant can be taken uniform over the coefficients: use the single double cover $w^2=\prod_vF^{(v)}$ on $U$, embed it as a closed affine variety by adjoining an inverse of the deleted polynomial, and apply the bounded-degree Betti estimate of Katz \cite{Katz}. This argument avoids a dependence on the degree $P$ of the original univariate polynomial. For at most $2(R+1)$ functions all ambient dimensions and defining degrees are bounded in terms of $R,j$.

\subsection{A sparse-support vanishing result}
\begin{proposition}\label{prop:sparse}
In the above cyclic model, if $j\ge6$, then $H_c^{2j-1}(U,\mathcal L_{\mathbf1})=0$. Consequently the error in \eqref{eq:hightrace} is $O_{R,j}(q^{1-1/j})$.
\end{proposition}
\begin{proof}
Choose the coordinates $x_0,x_3$. No consecutive three-coordinate window includes both when $j\ge6$. Project onto the other coordinates. The geometric generic fibre is a product of two punctured affine lines and the restricted sheaf an external product of two nontrivial rank-one Kummer sheaves: every factor of the defining function involves at most one of the chosen variables after fixing the others. Each variable is involved in a main numerator unique to its divisor; over the generic base its roots are disjoint from those of the other distinct main divisors involving this variable, and their multiplicities remain odd under purely inseparable extensions. Thus neither one-variable layer is trivial. By K\"unneth the geometric generic fibre has $H^0=H^1=0$. Shrink the base to a dense open over which the direct images in degrees zero and one are lisse. They vanish there, so Leray gives $H^1=0$ on the restricted total space. Restriction on $H^1$ from the original smooth $U$ is injective, hence $H^1(U,\mathcal L_{\mathbf1})=0$. Duality gives the desired vanishing; the remaining compact cohomology has degrees at most $2j-2$ and the eigenvalue bound follows from \eqref{eq:itergen}.
\end{proof}
More generally $\lfloor j/3\rfloor$ coordinates can be separated, giving vanishing below that degree on the geometric generic fibre. We do not infer the analogous total-space vanishing above degree one: restriction on higher cohomology need not be injective, and the deleted fibres can contribute Gysin terms.

\subsection{Consequences for differential uniformity}
Expanding any fixed sign pattern for the $2(Q+1)$ endpoint functions, \eqref{eq:hightrace} gives
\[
 \#\{t\notin\F_Q:\text{all prescribed signs hold}\}=
 \frac{q-Q}{2^{2(Q+1)}}+O_{R,j}(q^{1-1/(2j)}).
\]
Here $Q\le R$ and all nonempty subsets have the required independent square classes, so the estimate is uniform for the allowed $u$. When $j\ge6$ the improved error of Proposition~\ref{prop:sparse} applies. Choose every mixed root to have signs $(-,+)$. For sufficiently large $q$, this pattern is attained, giving $Q+1$ distinct actual differential inputs. This proves Theorem~\ref{thm:slopes}. For $Q=3$, the same reasoning gives the asymptotic count of any four-root composition with multiplicities $(n_{++},n_{+-},n_{-+},n_{--})$, summing to four:
\[
 A(n_{++},n_{+-},n_{-+},n_{--})=\frac{q}{256\prod n_{\alpha\beta}!}+O_{R,j}(q^{1-1/(2j)}),
\]
because each fibre is a free orbit of order 24. In particular $A_3\sim q/256$ and $A_4\sim q/3072$ for the fixed slopes in this layer.

\section{Discussion and remaining questions}
The fixed-exponent results are uniform in the nondegenerate patching parameter. In the wild case, the principal elementary obstruction is \eqref{eq:decomp}; it reduces all possible composite-multiplier failures of primitivity to special divisors of $m$. It does not yet prove indecomposability for every admissible odd composite $m$ with $p<m$. In that remaining range one needs to exclude the decomposition in \eqref{eq:decomp} and, where necessary, nonnatural primitive actions or affine-inequivalent common closures. The maximum critical-value multiplicity is a cheap test before invoking group classification. The finite set of excluded characteristics in Theorem~\ref{thm:fixed} is likewise not claimed to be sharp.

The varying-exponent result is qualitatively different. For near-half ternary exponents the arithmetic of the Frobenius graph reduces high-degree character sums to a bounded-degree surface. The exact small-degree collision equations and local monodromy give the square-root budget $3732$ in the required parameter layer. Together with direct witnesses, this closes the APN classification without a size condition on the odd extension degree. For a fixed rational slope the cyclic construction extends the mechanism; however $R=p^{|jk-bn|}$ and $j$ may grow when one approximates an arbitrary $k/n$. Even the improved exponent in Proposition~\ref{prop:sparse} is not enough unless the dependence of the Betti bound on these two quantities is controlled. A general uniform threshold, or a counterexample to its existence, is still an open target of the method. In particular we do not assert that all $p^k+1$ patched monomials for arbitrary $p,k,n$ are non-APN.

\end{document}